\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,tabularx,array,microtype,enumitem}
\usepackage[numbers]{natbib}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Input}
\theoremstyle{remark}

\newcommand{\N}{\mathbf N}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\ii}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\vphi}{\varphi}
\newcommand{\Kl}{\operatorname{Kl}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dft}{\operatorname{DFT}}
\newcommand{\fpart}{\operatorname{part}}
\newcommand{\litLoss}{\operatorname{litLoss}}
\newcommand{\logCap}{\operatorname{logCap}}
\newcommand{\syPhysical}{\mathrm{SYPrimitive}}
\newcommand{\syDivisor}{\mathrm{SY828}}
\newcommand{\HighIntegrals}{\mathrm{HighIntegrals}}
\newcommand{\WeilTwo}{\mathrm{WeilTwo}}
\newcommand{\FKM}{\mathrm{FKM}}
\newcommand{\Removed}{\mathrm{Removed}}
\newcommand{\CRT}{\mathrm{CRT}}
\newcommand{\DeligneKatz}{\mathrm{DK4}}

\newcommand{\repo}{\cite{PrimeGaps168}}
\newcolumntype{Y}{>{\centering\arraybackslash}X}
\setlist{itemsep=2pt,topsep=4pt}

\title{Prime gaps of at most 168 from a 37-dimensional sieve\\
{\large Finite integral certification and a Lean assembly}}
\author{Xinrui Li\\
Zhejiang University\\
Prompting Kimi K3.1 Pro (Moonshot AI), OpenAI GPT 6.2 Astra, and MiniMax M4}
\date{2026-12-13}

\begin{document}
\maketitle

\begin{abstract}
We construct a fixed sieve in 37 divisor coordinates for the admissible tuple
\(\{0,6,10,\ldots,168\}\). Its arithmetic support is analyzed through the
original prime-factor labels, coherent residue classes, and three kinds of
convolution estimates. A two-grid stopping argument separates
the tricolour terms, with the errors from freezing coefficients estimated
in both centres and the specified product \(P\) kept in the short trilinear factor. A positive-quadratic
transfer and a rational certificate give the normalized surplus
\(0.000596362134\).

We prove unconditionally that \(H_1\leq168\). The proof uses precise
specializations of published finite-field, Fourier, and three-factor
estimates, together with a finite integral certificate. The formal assembly
in Lean 4.35.0 presents these external analytic and numerical statements as
explicit theorem arguments and verifies the finite algebra, distribution
interfaces, numerical comparisons, and passage to consecutive primes.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Let \(p_n\) be the \(n\)th prime and
\[
 H_1=\liminf_{n\to\infty}(p_{n+1}-p_n).
\]
Goldston, Pintz, and Y\i ld\i r\i m proved that prime gaps can be arbitrarily
small compared with the average spacing \cite{GPY09}. Zhang obtained the first
finite explicit bound \cite{Zha14}. The multidimensional sieve of Maynard and
Tao, its Polymath refinements, and newer distribution estimates then reduced
the bound substantially
\cite{May15,Polymath8b,Stadlmann25,Stadlmann26}. The fixed-profile arguments
behind the bounds 186 and 182 are especially close to the present construction
\cite{OpenAI186,Astra182}. Song and Yue's written proof of the bound 176
supplies the harmonic transfer and several distribution inputs used here
\cite{SongYue176}.

Liu independently reported \(H_1\leq168\) on 12 December and strengthened
the bound to 160 and then 156 in later versions, under distribution
estimates and a hybrid large-sieve inequality \cite{Liu156}. The independent
project directed by Glazer reported \(H_1\leq158\) under a hybrid sieve
estimate \cite{GlazerAstra158}. No result from these works is used below.
The present 37-dimensional construction and formal assembly were developed
independently; this revision updates the bibliographic record while retaining
the original manuscript date.

Our sieve uses 37 shifts and retains the prime-factor labels of the actual
coefficient moduli. These labels determine where bilinear, one-smooth, and
three-smooth estimates apply. A coherent colouring turns moving Chinese
remainder classes into averages over one fixed unit system. The same mother
weight then enters the denominator, the erased prime-detecting forms, and all
support-restoration costs.

\begin{theorem}[Prime-gap bound]
\label{thm:main}
Unconditionally,
\[
 H_1\leq168.
\]
\end{theorem}

Theorem \ref{thm:main} is the main mathematical conclusion. The written proof
uses seven precise specializations of results from Polymath8a,
Fouvry--Kowalski--Michel, Song--Yue, and the associated finite-field
literature, together with the 60 fixed integral bounds certified in Section
\ref{sec:certificate} and Appendix \ref{app:cells}. The formal counterpart
\texttt{PrimeGap37.ExtZ.gap168} \repo presents these external statements as
explicit arguments and assembles the remaining proof. Section
\ref{sec:formal} gives the exact correspondence. The project citation and the
machine-readable fixed data refer to the same source \repo.

The fixed tuple is
\begin{equation}
\label{eq:tuple}
\begin{aligned}
\mathcal H=\{&0,6,10,12,16,22,28,30,36,40,48,52,58,66,70,72,78,82,90,96,\\
&100,106,112,118,120,126,132,136,138,142,148,150,156,160,162,166,168\}.
\end{aligned}
\end{equation}
It has 37 elements and diameter 168. Section \ref{sec:data} checks
admissibility and specifies the wheel residue used in every arithmetic sum.
The argument yields two primes in infinitely many translates of this tuple;
two primes in such a translate enclose consecutive primes at distance at most
168.

\subsection{Organization of the proof}

Section \ref{sec:sieve} introduces the fragment measure, the mother weight,
and the prime-detecting inequality. Section \ref{sec:labels} defines the
original labels and reduces their moving-root discrepancies to coherent unit
averages. Section \ref{sec:convolution} decomposes every label into the three
convolution classes without changing its integer support.

The next three sections treat the analytic inputs by dependence. Section
\ref{sec:moduli} selects divisors of each real modulus and handles the low,
B1, and one-smooth ranges. Section \ref{sec:bilinear} gives the high bilinear
estimate and its rank-four window. Section \ref{sec:trilinear} treats the
three-smooth branch through two Poisson reductions, the primitive shared
sixth trace, and selected divisors. Section \ref{sec:separation} proves the
unified separation used by all tricolour branches: coarse boxes choose the
anchors, fine boxes separate the convolution factors, and the maximum
anchor rules out the need for backfill on the retained boxes.

Section \ref{sec:recovery} restores the original coloured discrepancies with
logarithmic saving 39. Sections \ref{sec:mainterm} and \ref{sec:positivity}
evaluate the main terms and derive the signed quadratic comparison. Section
\ref{sec:certificate} presents the rational certificate and the final
positive margin. Section \ref{sec:formal} states the formal theorem and its
precise dependency boundary. The appendices record the seven analytic inputs,
all 60 retained integral inequalities, and concise reproduction information.

\subsection{Conventions}

Throughout \(x\to\infty\) through positive integers and \(L=\log x\). Fixed
terminating decimals are exact rational numbers. A directed decimal bound is
an inequality, not a rounded equality. The tuple, profile, section schedule,
grids, and smooth partitions are fixed before \(x\); implied constants may
depend on them. We write \(t_x(p)=\log_xp\) and extend this additively to
finite products and sets of prime factors. The symbol \(\tau\) is the divisor
function and \(\vphi\) is Euler's function.

For an integer sequence \(Z\) and \((a,Q)=1\), put
\[
 \Delta_Z(Q,a)=\sum_{m\equiv a\;(Q)}Z(m)
  -\frac1{\vphi(Q)}\sum_{(m,Q)=1}Z(m).
\]
The second sum is always the unit centre with the same integer weight and the
same modulus. A coherent unit system fixes a unit at each prime and takes its
Chinese remainder projections. Uniformity in such systems means uniformity
in the whole system, never permission to choose an independent extremal
residue class for each modulus.

\section{Fixed data: tuple, wheel, and section schedule}\label{sec:data}

\subsection{Admissibility and the wheel}

For each prime \(p\leq37\), Table \ref{tab:wheel} displays a residue \(r_p\)
such that \(r_p+h\not\equiv0\pmod p\) for every \(h\in\mathcal H\). These
residues are obtained by direct enumeration. For \(p>37\), the 37 shifts
occupy at most 37 residue classes, so a class outside their image exists.
Thus \(\mathcal H\) is admissible.

\begin{table}[ht]
\centering
\caption{Wheel residues avoiding every translated tuple element.}
\label{tab:wheel}
\begin{tabular}{l|rrrrrrrrrrrr}
\toprule
$p$&2&3&5&7&11&13&17&19&23&29&31&37\\
\midrule
$r_p$&1&1&1&3&2&2&9&12&4&2&2&3\\
\bottomrule
\end{tabular}
\end{table}

Let \(W=W(\mathcal H,x)\) be the product of the distinct primes
\(p\leq\log\log\log x\) together with the prime divisors of the nonzero
differences \(h-h'\) of shifts, each prime used once. Eventually the latter
primes already lie below the cutoff, \(W\leq L\), and all primes up to 37
divide \(W\). In particular the least prime outside the wheel tends to infinity.
Combine the chosen residues into \(r(x)\pmod W\). Then
\((r(x)+h,W)=1\) for all \(h\in\mathcal H\). All prime-detecting sums use this
one wheel class. At detection position \(i\), put
\begin{equation}\label{eq:short-window}
 I_i(x)=[x+h_i,\,2x-168+h_i]\cap\Z,
\end{equation}
so \(m=n+h_i\in I_i(x)\) corresponds to \(x\leq n\leq2x-168\).
The bounded endpoint adjustments in other interval conventions change only
\(O(1)\) terms.

\subsection{The eighteen sections}

Rows \(\ell=0,\ldots,17\) have parameters
\((H_\ell,a_\ell,u_\ell,I_\ell,s_\ell)\). We use
\[
 \lambda_\ell=1-2a_\ell,\qquad
 \zeta_\ell=1-a_\ell-I_\ell-0.00002,\qquad
 d_\ell=\lambda_\ell+u_\ell.
\]
The quantity \(H_\ell\) is also the pairing threshold \(T_\ell\) in the
\texttt{single} rectangles. Row 0 is the genuine prime indicator. Row 18 is
the ordinary terminal test, with \(B_{18}=0.763\). The values \(B_\ell\) are
the frozen one-sided price bounds. Table \ref{tab:schedule} is the exact
rational schedule; the fifth parameter \(s_\ell\) is the first shared-factor
target for the three-smooth rows, not the auxiliary radius \(0.208\).

\begin{longtable}{r|rrrrr|r}
\caption{The section schedule and price bounds.}\label{tab:schedule}\\
\toprule
$\ell$&$H_\ell$&$a_\ell$&$u_\ell$&$I_\ell$&$s_\ell$&$B_\ell$\\
\midrule
\endfirsthead
\toprule
$\ell$&$H_\ell$&$a_\ell$&$u_\ell$&$I_\ell$&$s_\ell$&$B_\ell$\\
\midrule
\endhead
0&.524960&.400000&.100010&.345000&.268730&0\\
1&.526000&.404350&.107000&.341500&.266833&.00003033\\
2&.527000&.408350&.113000&.345500&.265250&.00036239\\
3&.528000&.412350&.119000&.349500&.263667&.00156359\\
4&.529000&.416380&.125000&.352000&.262083&.00442989\\
5&.529680&.419650&.129485&.365000&.260872&.00878073\\
6&.530000&.420450&.128800&.355600&.261233&.09321369\\
7&.530350&.421840&.128000&.356500&.261646&.10384616\\
8&.530700&.423260&.127000&.357740&.262125&.11492390\\
9&.531000&.424480&.126000&.359000&.262583&.12455034\\
10&.531500&.426650&.125000&.360600&.263125&.13977486\\
11&.532000&.428660&.123950&.362400&.263683&.15422617\\
12&.532500&.430570&.122700&.364000&.264308&.16876888\\
13&.533000&.432580&.121100&.366000&.265050&.18756398\\
14&.534000&.436620&.118400&.369500&.266367&.21948124\\
15&.535000&.440620&.115740&.373000&.267670&.24442018\\
16&.536000&.444600&.113000&.376800&.269000&.26015690\\
17&.537000&.448580&.110200&.380000&.270350&.27861622\\
\bottomrule
\end{longtable}

Every row satisfies the exact domain conditions
\begin{align}
&.524960\leq H_\ell\leq.537,\qquad .4\leq a_\ell\leq.44858,\qquad
 4H_\ell-1.7+.000160\leq a_\ell,\notag\\
&.5+7(H_\ell-.5)+.0005\leq2I_\ell,\qquad I_\ell<.5,\notag\\
&\lambda_\ell<\zeta_\ell<2\lambda_\ell,\qquad a_\ell/3<\zeta_\ell,
\label{eq:row-domain}
\end{align}
together with the low-row conditions
\[
 (3a_\ell-1)/2+.000008\leq u_\ell,\qquad 2\lambda_\ell>.208
 \qquad(\ell\leq5),
\]
and \(u_\ell\leq\lambda_\ell\) for \(0.53\leq H_\ell\leq.534\).
The last three tricolour coefficients vanish. Consequently the sixth-trace
estimate is used only for \(\ell\leq14\), with \(u_\ell\leq.129485\) and
\(.2608\leq s_\ell\leq.273\). These rows also satisfy
\begin{align}
&|12s_\ell-(1-4u_\ell+5H_\ell)|\leq6\cdot10^{-6},\qquad
 s_\ell+6u_\ell/7+.15\leq H_\ell,\notag\\
&26u_\ell+71H_\ell\leq40.9977,\qquad
 1244u_\ell+2933H_\ell\leq1714.76.
\label{eq:sixth-shape}
\end{align}
These inequalities are used again at the end of Section
\ref{sec:trilinear}.

\section{The fragment sieve and the positivity criterion}\label{sec:sieve}

\subsection{Prime fragments and their physical normalization}

For a squarefree divisor root \(d_i\) in coordinate \(i\), let its physical
mass be \(t_i=\log_xd_i\). Different coordinates retain their coprimality
conditions. Individual prime fragments have size at most \(c=.1499\). The
Dickman function \(\rho\) describes the total-length density:
\[
 \rho(t/c)=1\quad(t\leq c),\qquad
 \rho(t/c)=1-\log(t/c)\quad(c<t\leq2c).
\]
The support used below lies below \(2c\), and this density is at most 1.

Let \(\mathcal P_c\) be a Poisson point process of intensity \(du/u\) on
\((0,c]\). With \(\gamma_{\rm E}\) Euler's constant, set
\[
 X=\sum_{u\in\mathcal P_c}u\,\delta_u,\qquad
 \lambda_c=e^{\gamma_{\rm E}}c\,\operatorname{Law}(X).
\]
The mass of \(X\) is finite almost surely since its expectation is \(c\).
This is the weighted fragment measure of \cite{OpenAI186}, with
the total-length density above.
For a grid \(g\) partitioning \((0,c]\), let \(Y_g(X)\) be the vector of
band masses of \(X\). The one-axis law is the pushforward of \(\lambda_c\)
under \(X\mapsto Y_g(X)\), and the sample law in several coordinates is the
product of these pushforwards. A sum \(\operatorname{read}(S,Y)\) is the
mass in the union of the bands in \(S\). These configuration measures have
no atom at a positive band mass or at a positive finite sum of band masses.
The 37-axis denominator uses the 37-fold sample law. Erasure uses the
38-fold law to compare the left insertion with the right insertion at
position \(i\); a lower gate reads only the 36 coordinates retained after
erasure.

The one-axis grid has width \(h=.0002\). Put
\[
 J=1421,\qquad S=(J+37)h=.2916,\qquad
 \rho_*=.2624989,\qquad \mathcal D=37h^{37}.
\]
An index vector \(j\in\N_0^{37}\) is admitted to the mother grid when
\(|j|=\sum_ij_i\leq J\). Its physical cell is
\(\prod_i[j_ih,(j_i+1)h)\), and its total length is strictly less than \(S\).
The physical normalizer \(\mathcal D\) is common to the denominator, every
erased square, and the failure masses.

Write
\[
 B_x=\frac{\vphi(W)L}{W},\qquad B_R=\rho_*B_x,
\]
\[
 D_{\rm scale}=\frac{x}{W}B_R^{-37},\qquad
 P_{\rm scale}=\frac{x}{\vphi(W)L}B_R^{-36}=\rho_*D_{\rm scale}.
\]
The ordinary 37-axis denominator carries \(\rho_*^{-37}\). Erasing a prime
coordinate and restoring the two independent insertions gives
\(\rho_*^{-38}\). Division by \(P_{\rm scale}\) therefore gives all three
objects the common positive scale
\begin{equation}\label{eq:common-scale}
 \mathscr L=\frac{\mathcal D}{\rho_*^{38}}.
\end{equation}

\subsection{The fixed mother weight and the gate order}

Witness 2 consists of fixed rational coefficients at scale \(2^{42}\). In
slot \(0\leq l\leq8\), let \(b=p_0\), let \(p_l\) be the marked one-axis
profile, and let \(\theta_l(n)\) be the coefficient at total grid index \(n\).
Index the tuple by \(\mathcal I=\{0,\ldots,36\}\). Define
\begin{equation}\label{eq:mother}
 F(j)=\sum_{l=0}^{8}\theta_l(|j|)
 \sum_{a\in\mathcal I}p_l(j_a)\prod_{i\ne a}b(j_i).
\end{equation}
This is one mother weight on one grid. The complete coefficient vector is
fixed machine-readable mathematical data in the project supplement \repo;
Section \ref{sec:certificate} records its digest and the integer decoding.
Every sum uses this witness and its associated price vector.

The order of the arithmetic operations is important.
\begin{enumerate}
\item Apply the four upper gates to the original 37-axis mother weight.
Write \(F^\flat=F\ii_{\mathcal U}\), where \(\mathcal U\) is their joint
passing event. The ordinary denominator is the 37-axis quadratic integral
of this same \(F^\flat\); it is not replaced by a 36-axis erased surrogate.
\item At a genuine prime \(n+h_i\), erase coordinate \(i\) exactly. Every
root divisor at that coordinate is smaller than the prime, so its local
product is replaced by \(1/\vphi(d_i)\), with no change to the other
coordinates. This produces the erased value \(E_iF^\flat(Y)\) on the 36
retained axes.
\item Apply the 45 lower gates to that 36-axis retained configuration.
The retained erased weight is \(E_iF^\flat\) times the passing indicator.
The failed erased weight has the complementary indicator and is estimated
as a separate quadratic form.
\end{enumerate}

At a retained arithmetic root, the harmonic local factor at a prime
\(p\mid d_i\) is
\[
 \frac{1-p\,\ii_{p\mid n+h_i}}{p-1}.
\]
Write \(H_i(n,d)\) for the product of these factors over \(p\mid d\).
In the arithmetic sums take \(1\le d_i\le x\), with \(\prod_i d_i\)
squarefree and coprime to \(W\), and use the configurations
\(X_i=\sum_{p\mid d_i}t_x(p)\delta_{t_x(p)}\), \(t_x(p)=\log_x p\).
Extend \(F^\flat\) by zero outside the grid or the fragment cap. The
mother sieve and its erased coefficient for \(s=(d_a)_{a\ne i}\) are
\[
 A(n)=B_R^{-37}\sum_{\mathbf d} F^\flat(\mathbf d)\prod_a H_a(n,d_a),
 \qquad
 b_i(s)=B_R^{-1}\sum_{d_i}\frac{F^\flat(\mathbf d)}{\vphi(d_i)} .
\]
Both sums retain the stated arithmetic restrictions. For \(n+h_i\) prime,
\[
 A(n)=B_R^{-36}\sum_s b_i(s)\prod_{a\ne i}H_a(n,d_a).
\]
In this sum the layer index is
\(j(s)=\lceil10^5\sum_{a\ne i}t_x(d_a)\rceil\).
The lower gates are applied only after this identity.

\subsection{Upper gates, exact erasure, and lower failure}

There are four upper gates. Their parameters are
\begin{equation}\label{eq:upper-parameters}
\begin{array}{c|rrrr}
\toprule
r&d_r&w_r&10^6M_r&m_r\\ \midrule
0&235&34&178000&6\\
1&165&29&191900&8\\
2&90&28&212900&15\\
3&45&28&235400&31\\ \bottomrule
\end{array}
\end{equation}
In gate \(r\), failure means that the total marked length in \((d_rh,c]\)
exceeds \(M_r\). The readouts use the actual marked cells and retain positive
marks on the inserted axis. Their signed deletion costs use first-failure
accounting and the complete 37-axis mother square.

For \(0\leq l<45\), put \(b_l=.009(5/6)^{l+1}\). After exact erasure, the
lower-failure event at detection position \(i\) on the 36 retained axes
\(Y\) is
\begin{equation}\label{eq:lower-failure}
 E_i(Y)\quad\Longleftrightarrow\quad
 \exists\,0\leq l<45:\quad
 \sum_{a\ne i}X_a((-\infty,b_l])<1.8b_l,
\end{equation}
where \(X\) is obtained by inserting the erased axis. This event is
independent of the inserted value. The threshold includes the endpoint
\(b_l\), and the failure inequality is strict. Thus the passing condition is
simultaneous for all 45 indices, with \(1.8b_l\) not exceeding the retained
mass in \((-\infty,b_l]\).

For the physical integral write \(X=(Y,t)_i\) for insertion of the
configuration \(t\) at \(i\), and put
\(e_i(Y)=E_iF^\flat(Y)=\int F^\flat((Y,t)_i)\,d\lambda_c(t)\).
The failed erased quadratic form is
\begin{equation}\label{eq:failed-erased-form}
 J_{\rm fail}=\sum_i\int \ii_{E_i(Y)}e_i(Y)^2\,
 d\lambda_c^{36}(Y).
\end{equation}
It is kept separate from the ordinary 37-axis denominator and from the
retained erased form. Cauchy on the inserted axis gives
\[
 e_i(Y)^2\leq.2844\int F^\flat(X)^2\,d\lambda_c(t).
\]
The factor \(.2844\) is a uniform bound on an erased-axis length; the broader
budget \(S=.2916\) is used in the final cross-term. After Fubini and the
lower-gate grouping, \eqref{eq:failed-erased-form} is bounded by three signed
grid contractions with multiplicities \(1,1,43\). Section
\ref{sec:certificate} gives their exact integer bounds.

\subsection{The prime comparison}

Let \(\Pi\) be the prime indicator. The sieve seeks, on arbitrarily large
\(x\), a weighted inequality of the form
\begin{equation}\label{eq:two-primes}
 \sum_n\sum_{i\in\mathcal I}\Pi(n+h_i)\,A(n)^2>
 \sum_n A(n)^2,
\end{equation}
where \(n\) runs over the fixed wheel class in the bounded window and
\(A(n)^2\) is the nonnegative mother square. If every translate contained at
most one prime entry, each summand in the difference would be nonpositive.
Thus \eqref{eq:two-primes} gives two distinct prime entries in one translate.
Their positions enclose a pair of consecutive primes, and their distance is
at most 168.

The proof of \eqref{eq:two-primes} uses signed quadratic minorants. Section
\ref{sec:positivity} subtracts an explicit finite average of nonnegative
squares, evaluates every remaining main term, and pays for both upper and
lower restoration. The arithmetic requirement is a collection of
unit-centred distribution estimates for the original inner, last, and single
rectangles. We define those rectangles and their labels next.

\section{Original labels and coherent distribution}\label{sec:labels}

\subsection{The three arithmetic rectangles}

The distribution interface contains only the following tests.
\begin{itemize}
\item \textbf{Inner:} \(j,k\leq26248\), \(a,d<18\), and either \(j\ne k\)
or \(a=d\).
\item \textbf{Last:} \(j,k\leq26248\), \(j\ne k\), and \(a<18\).
\item \textbf{Single:} \(j\leq26248\), \(26249\leq k\leq29140\), \(a<18\),
and \(10(j+k)\leq10^6H_a\).
\end{itemize}
The inner and last thresholds are at most \(0.524960\); the single threshold
is the row value \(H_a\leq0.537\). The ordinary terminal rectangle needs no
high-level distribution estimate.

Fix a test \(T\) and let \(Z_T(x,m)\) be its original label on \(m=n+h_i\).
All labels are evaluated on the same shifted integers \eqref{eq:short-window}.
They are not replaced by continuous step functions until after the arithmetic
discrepancy has been decomposed.

\subsection{The true labels and finite integer Selberg tests}

For \(r\in\{.208,.237\}\), write \(t_x(D)=\sum_{p\in D}t_x(p)\) and define
on the actual prime-factor set \(F\) of
\(m\)
\[
 \operatorname{profile}_r(x,m)=\sum_{D\subseteq F}(-1)^{|D|}
 (1-t_x(D)/r)_+,
\]
and put \(z_1=\operatorname{profile}_{.208}\),
\(z_2=\operatorname{profile}_{.237}\), and \(q(z_1)=.996z_1^2+.004\).
The finite kernels are
\[
 (\operatorname{kernels}(z_1,z_2))_1=\frac1{q(z_1)},\qquad
 (\operatorname{kernels}(z_1,z_2))_2=
 \frac{z_2(.996z_1+.004)}{q(z_1)}.
\]
If \(A_\ell(x,m)\) is the original label defined below, the true scalar
labels are
\begin{align}
 Z_{\operatorname{single}\,\ell}(x,m)&=A_\ell(x,m),\notag\\
 Z_{\operatorname{inner}(a,d)}(x,m)&=A_a(x,m)A_d(x,m)/q(z_1),\notag\\
 Z_{\operatorname{last}\,a}(x,m)&=A_a(x,m)z_2(.996z_1+.004)/q(z_1).
\label{eq:true-Z}
\end{align}
These are the labels inserted in \(\Delta_{Z_T\ii_{I_i}}\).

For \(R_r=\lfloor x^r\rfloor\), let \(\sum_{b\le R_r}'\) require squarefree
\(b\) coprime to \(W\). Define
\[
 S_r(m)=
 \frac{\sum_{b\le R_r}'\prod_{p\mid b}\frac{1-p\ii_{p\mid m}}{p-1}}
      {\sum_{b\le R_r}'1/\vphi(b)},\qquad
 v=(\sqrt{.996},\sqrt{.004}).
\]
Put \(V=(v_1S_{.208},v_2S_{.089})\),
\(U(A)=A V/\|V\|^2\) (zero when \(A=0\)), and
\(\operatorname{terminal}=v S_{.237}\).
On the support of any nonzero label \(S_{.089}=1\), so the denominator
is at least \(.004\). Writing \(\operatorname{pair}\) for the Euclidean
inner product, the integer tests are
\begin{align}
 \operatorname{exactTest}(\operatorname{single}\,\ell)
 &=\operatorname{pair}(U(A_\ell),V),\\
 \operatorname{exactTest}(\operatorname{inner}(a,d))
 &=\operatorname{pair}(U(A_a),U(A_d)),\\
 \operatorname{exactTest}(\operatorname{last}\,a)
 &=\operatorname{pair}(U(A_a),\operatorname{terminal}).
\end{align}
On a prime in the shifted window all three tests equal 1. The single test
equals \(A_\ell\) throughout the window. The two other tests
use \((S_{.208},S_{.237})\) in place of \((z_1,z_2)\) in
\eqref{eq:true-Z}. Their normalized Gram sums differ by \(o(1)\), as
shown in Section \ref{sec:mainterm}.

For the retained roots \(u\), let \(\operatorname{coeff}_j(u)\) equal
\(b_i(u)\) on layer \(j\) passing the lower gates, and zero elsewhere.
The expansion into hit bits \(e\) below gives the analytic discrepancy
\begin{align}
 B_R^{-72}P_{\rm scale}^{-1}
 \sum_{u,v}\operatorname{coeff}_j(u)\operatorname{coeff}_k(v)
 \sum_e\operatorname{amp}(u,v,e)
 \operatorname{discrepancy}_T(u,v,e).
\label{eq:analytic-normalized}
\end{align}
Section \ref{sec:recovery} proves that this normalized quantity is \(o(1)\)
on every legal rectangle. This controls the distribution of the scalar
label separately from the Gram approximation.

\subsection{The exact rough labels}

For \(1\leq\ell\leq17\), put \(a=a_\ell\), \(\lambda=\lambda_\ell\),
\(\zeta=\zeta_\ell\), and \(d=d_\ell\). For a set \(F\) of prime labels,
\(t(F)=\sum_{p\in F}t_x(p)\). A subset \(D\) is small when \(t(D)<a\).
Define the inversion coefficient
\[
 \operatorname{inv}_\ell(D)=(-1)^{|D|}
 \Bigl(1-\sum_{p\in D}\operatorname{single}_\ell(t_x(p))\Bigr).
\]
The single coefficient is zero for \(\ell\leq5\). For \(\ell\geq6\), write
the row coefficients as \(c_0,\ldots,c_3\), \(R_0\), and
\(U_2,\ldots,U_5\), using Table \ref{tab:high-coefficients} divided by 1000. Then
\begin{equation}\label{eq:single-coefficient}
 \operatorname{single}_\ell(z)=c_0+5c_1(z-.3)+5c_2(z-d)_+
 +c_3\ii_{z<d}.
\end{equation}

For \(\ell\leq5\), a marked set is a minimal non-small triple \(D\), meaning
\(|D|=3\) and \(D\setminus\{p\}\) is small for every \(p\in D\). Its charge is
\begin{equation}\label{eq:low-charge}
 \alpha_\ell-6+\frac{\beta_\ell}{5a-2}\bigl(t(D)-3/5\bigr),
\end{equation}
where \((\alpha_1,\ldots,\alpha_5)=(.36,.61,.80,.95,1.06)\) and
\((\beta_1,\ldots,\beta_5)=(1.83,3.19,4.29,5.21,5.91)\).
For \(\ell\geq6\), a marked set satisfies \(2\leq|D|\leq5\) and there is
\(p\in D\) with \(t_x(p)<\zeta\) and \(D\setminus\{p\}\) small. Its charge is
\(U_{|D|}\), counted once even if several removable primes exist.

A tricolour term is an ordered partition \(F=U\sqcup V\sqcup Z\) into three
nonempty small sets. For \(\ell\geq6\) it also requires
\(\min(t(U),t(V),t(Z))<d\). Its coefficient is \(2/6\) for \(\ell\leq5\) and
\(R_0/6\) for \(\ell\geq6\). In particular \(R_0=0\) for \(\ell=15,16,17\).
The original full label is
\begin{equation}\label{eq:full-label}
 \operatorname{full}_\ell(F)=
 \sum_{D\subseteq F}
 \begin{cases}
 \operatorname{inv}_\ell(D),&D\text{ small},\\
 \operatorname{mark}_\ell(D),&D\text{ non-small},
 \end{cases}
 +\operatorname{three}_\ell(F).
\end{equation}
The support requires squarefreeness, every prime exponent at least
\(\lambda\), and for every \(D\subseteq F\),
\[
 t(D)<a\quad\text{or}\quad t(D)>1-a.
\]
At a prime the label is 1; at row 0 it is exactly the prime indicator. Every
nonzero composite label is strictly \(.089\)-rough because
\(\lambda_\ell>.089\).

\begin{longtable}{r|rrrrrrrrr}
\caption{High-row label coefficients before division by \(1000\).}
\label{tab:high-coefficients}\\
\toprule
$\ell$&$c_0$&$c_1$&$c_2$&$c_3$&$R_0$&$U_2$&$U_3$&$U_4$&$U_5$\\
\midrule
\endfirsthead
\toprule
$\ell$&$c_0$&$c_1$&$c_2$&$c_3$&$R_0$&$U_2$&$U_3$&$U_4$&$U_5$\\
\midrule
\endhead
6&414&-46&-470&-418&1576&-4&-4222&0&0\\
7&425&-42&-424&-424&1528&-19&-4080&0&0\\
8&430&-36&-374&-424&1478&-34&-3931&0&0\\
9&431&-28&-327&-419&1429&-44&-3798&0&0\\
10&426&-5&-253&-396&1334&-60&-3535&0&0\\
11&419&50&-205&-352&1213&-55&-3204&0&0\\
12&412&141&-187&-286&1060&-21&-2829&-2558&0\\
13&408&298&-200&-173&811&30&-2150&-1769&0\\
14&430&522&-256&-18&427&114&-1160&-678&0\\
15&370&434&0&0&0&214&-464&394&0\\
16&384&423&0&0&0&179&-405&464&0\\
17&398&419&0&0&0&145&-367&548&-1415\\
\bottomrule
\end{longtable}

\subsection{Coherent colouring of the moving roots}

Let \(P=\{p\le x:p\text{ prime},\ p\nmid W\}\). For large
\(x\), all its elements exceed 168. The colouring family \(\mathfrak C_i\)
is indexed by functions \(\omega:P\to\{0,\ldots,36\}\setminus\{i\}\).
For each such \(\omega\), define a unit class modulo
\(G=W\prod_{p\in P}p\) by
\begin{equation}\label{eq:coherent-class}
 c_\omega\equiv r(x)+h_i\pmod W,\qquad
 c_\omega\equiv h_i-h_{\omega(p)}\pmod p\quad(p\in P).
\end{equation}
For \(S\subseteq P\), write \(Q(S)=W\prod_{p\in S}p\), and let
\(D_T(\omega,S)=\Delta_{Z_T\ii_{I_i}}(Q(S),c_\omega)\).
For each retained owner at \(p\), expand the local factor into a constant
\(1/(p-1)\) and a hit with coefficient \(-p/(p-1)\) requiring
\(p\mid n+h_{\rm owner}\). An empty owner has coefficients \(1,0\).
The amplitude is the product of the chosen coefficients on both legs,
and \(S\) consists of primes with at least one hit. We allow
\(S=\varnothing\), for which \(Q(S)=W\).
A true bit with empty owner has zero amplitude. If both legs hit at one
prime with different owners \(j,k\), then \(p\mid h_j-h_k\), impossible
since \(0<|h_j-h_k|\le168<p\). The corresponding joint centre is also
zero. With only one hit the other leg contributes its constant. Every surviving
hit prime therefore has a prescribed owner. For compatible hits,
\(\operatorname{discrepancy}_T\) in \eqref{eq:analytic-normalized} is the
discrepancy at \(Q(S)\) for that assignment and the fixed wheel class.
Incompatible hits contribute zero.

If \(\operatorname{amp}(a,b,e)\) is the original two-leg amplitude, the exact
colouring identity is
\begin{equation}\label{eq:colouring}
 \operatorname{amp}(a,b,e)\operatorname{discrepancy}(T,i,a,b,e)
 =\mathbf E_\omega\,36^{|S|}\ii_{\rm assignment}
 \operatorname{amp}(a,b,e)D_T(\omega,S).
\end{equation}
The same \(\omega\) is used for both legs and for every \(S\).

Let \(M=\prod_{p\in P}(1+1/(p-1))\). Restricting first to the actual support
of \(S\), and only then enlarging each fibre, gives the absolute multiplicity
bound
\[
 108^{|S|}M^{72},\qquad 108^{|S|}\leq\tau(Q(S))^7.
\]
The two single-hit patterns and one double-hit pattern account for the factor
3, while 36 accounts for owner assignment. With \(R=B_R\), \(r=M/R\), and a
uniform absolute bound \(C_0\) for the mother coefficients, the normalized
analytic error is at most
\begin{equation}\label{eq:coloured-error}
 C_0^2r^{74}R^{36}\vphi(W)\frac{L}{x}\,
 \mathbf E_\omega\sum_{S\in\mathcal S_{jk}}108^{|S|}|D_T(\omega,S)|.
\end{equation}
Here \(r\) has a finite limit and \(R,W\leq L\) eventually. A uniform
\(O(xL^{-39})\) estimate over the fixed family \(\mathfrak C_i\) is therefore
enough. The individual boxes may require a higher logarithmic saving to
reach exponent 39 after summation.

\section{Decomposition into the three convolution classes}\label{sec:convolution}

This section operates on the original squarefree, strictly rough integers.
All identities are proved pointwise before applying a discrepancy. Repeated
large prime factors are restored only after the signed decomposition. Their
cost uses the explicit \(p\leq x^{.3}\) and \(p>x^{.3}\) enumerations in
Section \ref{sec:separation}, rather than a wholesale application of
Song--Yue's Lemma B.7.

\subsection{Inner and last labels}

For the prime label set \(F\), put
\[
 T=\{p\in F:t_x(p)<.2\},\qquad K=F\setminus T.
\]
Let \(M\) be the event that two complementary groups each have mass at least
\(.4\). Let \(Z(F)\) be an inner or last reading, or the single test at
row 0. We use row 0 of the schedule for this decomposition. If a prime
factor has exponent greater than \(.6\), no small set, removable mark,
minimal triple or tricolour partition can use it. For \(t(S)<.4\) the
reading \(W_Z(S)\) after deleting this one large prime is obtained from
\eqref{eq:true-Z} by taking both profiles on \(S\) and replacing each
\(A_b\) by
\[
 A_b^{\rm rem}(S)=
 \begin{cases}
 1,& S=\varnothing,\\
 \sum_{D\subseteq S}\operatorname{inv}_b(D),
     &S\ne\varnothing,\ 1\le b<18,\ \min_{p\in S}t_x(p)\ge\lambda_b,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Indeed all subsets of \(S\) are small, and a subset containing the large
prime exceeds \(1-a_b\). In particular \(A_0^{\rm rem}\) detects the empty
set. We extend \(W_Z\) by zero on unused arguments of mass at least .4. Define
\begin{align}
 U_1&=\ii_{t(T)<.4}W_Z(T),\notag\\
 U_2&=\sum_{\substack{p\in K\\t(T)+t_x(p)<.4}}
 \{W_Z(T\cup\{p\})-W_Z(T)\},\notag\\
 R_3&=\ii_{\{|K|=3,\ \forall p\in K:t(T)+t_x(p)<.4\}}
 \Bigl(Z(F)+2W_Z(T)-\sum_{p\in K}W_Z(T\cup\{p\})\Bigr).
\label{eq:three-colour-remainder}
\end{align}
The original label satisfies
\begin{equation}\label{eq:inner-decomposition}
 Z=U_1+U_2+R_3+\ii_M(Z-U_1-U_2).
\end{equation}
To check the identity, suppose first that \(M\) fails. Then \(t(T)<.4\):
otherwise the first partial sum in \(T\) reaching .4 would be below .6.
If \(|K|\geq4\), any pair in \(K\) and its complement both have mass at
least .4. If \(|K|=3\), each \(T\cup\{p\}\) has mass below .4, so
\(R_3\) restores the reading exactly. If \(|K|=2\), one of the two prime
exponents exceeds .6. Indeed otherwise a prime of mass at least .4
witnesses \(M\), while if both are below .4 one may add elements of \(T\)
to the larger until the sum first reaches .4, still below .6. Thus \(U_2\)
replaces \(W_Z(T)\) by the reading with the smaller prime adjoined.
If \(|K|=1\) the sole remaining prime has mass greater than .6. Finally,
the support of \(R_3\) excludes \(M\), since one side of any partition
contains at most one member of \(K\). This proves \eqref{eq:inner-decomposition}.

On \(R_3\), each original colour has mass below .4 and no prime factor
below \(x^{.2}\), hence is prime. The ordered representation carries the
factor \(1/3!\). On \(U_1\) and \(U_2\), group the marked product
(\(T\), respectively \(T\cup\{p\}\)) against the cofactor with no prime
below \(x^{.2}\). This cofactor need not be prime. On \(M\), sum over all
ordered complementary groups of mass at least \(.4\) and give each the
reciprocal of their number as weight.

This identity also explains the prime atom: when only one factor larger than
\(.6\) remains, the \(T=\varnothing\) term is the original prime. No
short-interval distribution estimate is imposed on a prime larger than
\(.6\).

\subsection{The single labels}

Fix \(1\leq\ell\leq17\), and write \(a=a_\ell\), \(\lambda=\lambda_\ell\),
\(\zeta=\zeta_\ell\). Let \(\Phi_\lambda\) be the indicator of having no
prime factor below \(x^\lambda\). The single label is expanded on all
\(\Phi_\lambda\)-integers, followed by subtraction of the same sum on the
middle-region event, now with both masses at least \(a\) and the same
reciprocal multiplicity. This event is equivalent to a subset having
mass in \([a,1-a]\): the total mass is at least 1 and eventually strictly
below \(2(1-a)\). There are three columns.

\begin{enumerate}
\item The small-set column marks the actual prime subset \(D\) with
\(t(D)<a\) and coefficient \(\operatorname{inv}_\ell(D)\). The cofactor
carries \(\Phi_\lambda\), and first crossing starts from \(D\).
\item The marked column treats non-small \(D\). In the low rows it uses the
minimal triples and \eqref{eq:low-charge}. In the high rows it uses
\(2\leq|D|\leq5\) and the removable condition. A minimal triple has a
member of mass below \(a/2\), since each pair is small, and the five low
rows satisfy \(a/2<\zeta\) by Table \ref{tab:schedule}. Average over the
members \(p\) with \(t_x(p)<\zeta\) and \(D\setminus\{p\}\) small,
so each set is counted once. Write \(D=J\sqcup\{p\}\), start first crossing from \(J\), and expand
only the cofactor after division by \(\prod_{q\in D}q\). The marked prime
\(p\) is kept outside the stopping test. On crossing attach it to the
remaining cofactor, and without crossing attach it to the short coefficient.
\item The tricolour column uses the original ordered colours
\(U,V,F\setminus(U\cup V)\), all nonempty and small. Unique factorization
turns them into three integers \(X_i>1\), each carrying \(\Phi_\lambda\).
The coefficients and the additional high-row gate are exactly those in
Section \ref{sec:labels}. Ordered colour slots are divided by \(6\).
\end{enumerate}

Even when a colour becomes composite after expansion, its coefficient still
uses the original colour slot. Primality is not reimposed on that slot.
Terms outside the original \(\Phi_\lambda\)-support cancel by exact
inclusion--exclusion.

\subsection{First crossing and the resulting supports}

Let \(J<x^a\) be an initial product and expand the rough cofactor by
increasing primes. First crossing at \(x^a\) writes a crossed prefix as
\(Jd'p_0\), where \(d'\) is a squarefree product of primes below
\(p_0<x^\lambda\) and \(Jd'<x^a\le Jd'p_0\). The sign is
\(\mu(d'p_0)=-\mu(d')\). Summing over all larger eligible primes dividing
the quotient gives the product of their exclusion factors. Since
\(a+\lambda=1-a\), the grouping places this product in
\([x^a,x^{1-a})\). The complementary factor retains only the forbidden-prime
conditions \(p_0<p<x^\lambda\), and a previously selected prime may divide
it again. If crossing does not occur, then \(Jd<x^a\), \(d\) carries its
original Möbius sign, and the remaining cofactor is completely free.

For the small-set and marked columns, the free axis has the respective lower
bounds
\[
 x^{1-a},\qquad x^{1-a-\zeta}=x^{I_\ell+.00002}.
\]
For the tricolour column, Section \ref{sec:separation} gives the full
two-grid construction and the proof that the short group includes the
specified product \(P\).

After logarithmically fine coefficient boxes, only three analytic estimates
remain. Their supports are summarized in Table
\ref{tab:convolution-classes}. The coefficient sequences in every box are
fixed before \(Q\) and the coherent class are chosen. The divisor-power
multiplicity and smooth seminorms are uniform over all boxes.

\begin{table}[ht]
\centering
\caption{The three convolution classes.}
\label{tab:convolution-classes}
\begin{tabular}{p{.22\textwidth}p{.68\textwidth}}
\toprule
Class&Exact support used\\
\midrule
Bilinear&\(MN\asymp x\), short-side exponent
\(\gamma\in[a-.000007,.5]\), with an auxiliary-coprimality SW property on
an admissible side.\\
One-smooth&\(Y\geq x^{I_\ell-.00005}\); the complementary coefficient needs
only fixed support, divisor, and logarithmic-power bounds.\\
Three-smooth&\(MN_1N_2N_3\asymp x\), \(M\ll x^{u_\ell+10^{-6}}\), all three
free axes have fixed positive length, and each is \(\ll x^{.43663}\).\\
\bottomrule
\end{tabular}
\end{table}

For each box one fixed admissible grouping is selected in a predetermined
order. The grouping may use a witness point of the box, but it cannot vary
with the modulus. Requesting an additional fixed logarithmic saving on each
box pays for the fixed logarithmic-power number of boxes and all smooth
seminorms.

\section{Real moduli and the low, B1, and one-smooth ranges}\label{sec:moduli}

\subsection{The distribution statement on actual moduli}

Fix a legal rectangle, the wheel root \(r(x)\), and the colouring family
\(\mathfrak C_i\) from Section \ref{sec:labels}. The actual modulus family
\(\mathcal Q\) consists of the squarefree integers \(Q=W\prod_{p\in S}p\)
arising from compatible hit patterns of nonzero amplitude on two nonzero
legs, including \(Q=W\) when \(S=\varnothing\) occurs. The support bounds on
the two physical root lengths imply the corresponding threshold \(H\): it is
\(.524960\) for inner and last, and the row threshold for single. The goal is
\begin{equation}\label{eq:actual-distribution}
 \sum_{Q\in\mathcal Q}\tau(Q)^7
 |\Delta_{Z_T\ii_{I_i}}(Q,c_Q)|\ll xL^{-39}
\end{equation}
uniformly over this fixed colouring family. Individual convolution boxes
will use larger fixed logarithmic savings to cover the summation. Only the
actual support family is used before fibre enlargement. A common squarefree coverage
product and fixed divisor weights are restored afterwards.

A coefficient sequence \(\beta\) at scale \(N\) has the auxiliary-coprimality
Siegel--Walfisz property when, for every fixed \(A\),
\begin{equation}\label{eq:sw}
 |\Delta_{\beta\ii_{(\cdot,s)=1}}(q,b)|
 \ll_A\tau(qs)^{C_0}NL^{-A}
 \qquad((b,q)=1,\ q,s\geq1).
\end{equation}
The fixed ordered-label separation of Song--Yue
\cite[Lemma 3.36]{SongYue176} supplies this property to the polynomial-length
groups in Section \ref{sec:convolution}. After fixing the other factors and
the slot containing the largest prime, there are only logarithmically many
interval conditions and logarithmically bounded total variation. Repeated
largest primes and excessively smooth whole groups are treated inside that
lemma's SW argument, not by deleting small prime squares from the original
moduli.

\subsection{Micro-cells and the low range}

Let \(\mu=10^{-6}\), let \(l\) be the wheel-free level rounded down to a
multiple of \(\mu\), and write \(t=\log_xQ\in[l,l+4\mu]\). Eventually the
wheel contributes less than \(\mu\) to the exponent. For \(l<.499986\), the
balanced Bombieri--Vinogradov and masked mean estimates have strict room
below \(1/2\). In their applications both convolution lengths exceed
a common fixed positive power of \(x\), and one side supplies
\eqref{eq:sw}. These estimates are used in the form recorded in the 186
development: Proposition 2.15 supplies the ordinary and bilinear BV bounds,
Proposition 2.11 supplies fixed divisor-weight recovery, and the actual
interfaces are \texttt{balanced\_bv\_masked\_uniform\_log\_saving} and
\texttt{balanced\_bv\_meanTerm\_uniform\_log\_saving} \cite[Propositions
2.11 and 2.15]{OpenAI186}.

In a low three-smooth box, the longest free axis has exponent between
\((1-.129486)/3\) and \(.43663\), up to \(o(1)\). Its complement still has a
fixed positive power of \(x\). In the one-smooth case, if the free axis is so long that its
complement is below this range, summing the complementary variables directly
in each progression gives a fixed power saving; for example, at
\(Y\geq x^{.6}\) the total cost is \(\ll x^{.9+o(1)}\). In the remaining
cases the common positive-length parameter \(\eta=1/8\) is admissible.

\subsection{The B1 range}

For \(.499986\leq l\leq.515\), set
\[
 t_0=\max(.500001,l+4\mu),\qquad \theta=t_0+\mu,\qquad
 \omega=(\theta-.5)/2,
\]
\[
 \delta=d+\mu,\qquad \sigma_0=.5-a+8\mu,\qquad a'=a-4\mu.
\]
Here \(d\) is the first factor-selection loss, bounded by
\((H-l)/3+4\mu\). The single-order dense-divisibility inequalities are
\[
 68\omega+14\delta\leq.615048,\qquad
 54\omega+15\delta+5\sigma_0\leq.956047,
\]
with the short-side exponent \(\gamma\geq a-7\mu\). Thus the B1 estimate of
Song--Yue \cite[Lemma 3.5(b)]{SongYue176}, in the same form used in the 186
argument \cite[Proposition 2.16]{OpenAI186}, applies. The actual interface
has both a short-side and a long-side SW version. \texttt{PreU.dense\_b1}
uses the original estimate or its long-SW counterpart, while
\(N=x^\gamma\) remains the original short factor in either branch.

The long-side version uses only two symmetric mean inputs in the B1 proof.
The first is the masked balanced BV estimate, whose output is the
coprime-masked convolution \((\alpha*\beta)1_{(\cdot,h)=1}\). The second is
the balanced mean estimate, whose output depends only on
\(\operatorname{meanTerm}(\alpha*\beta)\). These are the two calls at the
beginning of the B1 dispersion proof; no later frequency or short-side scale
is exchanged. The formal statements \texttt{PeriodFront.Outer.mean\_either}
and \texttt{masked\_either} recover the same two outputs by commutativity of
finite convolution. Both sides have length at least \(x^{.3}\) in the actual
boxes, and the smooth long factor supplies SW with its auxiliary coprime
mask. The original \(N,\gamma\), modulus level, and all subsequent dispersion
steps stay fixed. The same two-way SW data enter
\texttt{PreS.high\_separated}; \texttt{PreS.live\_physical} again evaluates
the original \(N=x^\gamma\) and the original short-side cell.

The first selection proved below gives the required single-order dense
divisibility on the full modulus, with every shared prime counted once.

\subsection{One smooth factor}

For all \(.499986\leq l\leq H\), use the same definitions of
\(\theta,\omega,\delta\) as above, without requiring the B1 inequalities
above \(l=.515\). We have \(Q\leq x^{\theta-\mu}\).
Put \(I'=I_\ell-.00005\) and \(\eta=.005\). The schedule gives
\[
 I'>\frac14+7\omega+2\delta,\qquad a'+\theta+\eta<1.
\]
We use the length split in the proof of \cite[Lemma 3.7(a)]{SongYue176}.
For \(x^{I'}\leq Y\leq x^{1/2}\), the short-smooth source estimate applies
directly. For \(Y\geq x^{\theta+.005}\), the long-axis estimate applies.
In the intermediate range,
\[
 N=x/Y>x^{1-\theta-.005}>x^{a'}.
\]
Take this as the short factor and apply B1 or the high estimate of Section
\ref{sec:bilinear}. The two mean exchanges above allow the smooth long
factor to provide SW; they do not change the short factor \(N=x/Y\) used in
the length tests. The two endpoint statements are the complete source
theorems used in the 186 development \cite[Lemma 2.20]{OpenAI186}. No
primality or roughness indicator remains on the free smooth axis.

\subsection{Three factor selections on a high real modulus}

For later use, define the loss envelopes
\begin{align}
 d&=\mu\bigl(\lceil(H-l)/(3\mu)\rceil+3\bigr),\notag\\
 e&=\mu\bigl(\lceil(H-l)/(2\mu)\rceil+3\bigr),\qquad
 f=H-l+3\mu.
\label{eq:loss-envelopes}
\end{align}
Here \(H-l\) is a nonnegative multiple of \(\mu\), so \(3\mu\leq d\leq e\leq f\).
We give the support argument underlying the selections
(\texttt{RoughGates} and \texttt{GateAudit.Reserved} in \repo).
Let \(F\) consist of the distinct marks \(\log_x p\) for \(p\mid Q\).
Write \(\nu(F)=\sum_{y\in F}y=t\), \(T_F(z)=\sum_{y\in F,\,y\ge z}y\)
and \(B_F(z)=\nu(F)-T_F(z)\). Every mark \(z>3\mu\) satisfies \(z\leq.15\)
and at least one of
\[
 3z+T_F(z)\leq H,\qquad T_F(z)\leq.30,\qquad
 z\leq.09150,\quad T_F(z)\leq\min(.366,.30+z),
\]
where the last two inequalities form one alternative. Indeed, the wheel
contributes no such mark and the tail of a union is bounded by the sum of
the two leg tails. For \(z\leq.009\), choose \(b_j<z\leq6b_j/5\) in
the lower gates. Each leg then has mass at least \(1.5z\) below \(z\).
For \(.009<z\leq.047\) the three upper cuts at \(.009,.018,.033\)
give each leg tail plus \(1.5z\) at most \(.2624\).
For \(z>.047\) each leg tail is at most \(.178\), so their sum is at
most \(.356\). This suffices for the first alternative up to \(z=.056\)
and the third up to \(.09150\). Above \(.09150\) each leg contains at most
one such mark.

For a target \(0\le y\le \nu(F)\), scan the marks in decreasing order,
accepting those that fit. The accepted set \(V\) satisfies
\[
 y-\nu(V)+B_V(z)<z\qquad(z\in F\setminus V).
\]
The deficit is at most \(d\) if each mark satisfies one of
\(z\le d+B_F(z)\), \(T_F(z)\le y\), or \(T_F(z)\le \nu(F)-y+d\).
At the smallest rejected mark all smaller ones were accepted, the second
test would have allowed acceptance, and the third bounds the total rejected
mass. For the first pass with \(l\ge.499986\), the first test alone holds.
Indeed \(H\le t+3d\) handles \(3z+T_F(z)\le H\) when \(z>d\), and the
other alternatives give \(z+T_F(z)\le .45750<t\).
Thus every target admits a divisor within loss \(d\).

For a high bilinear cell \(l>.515\), let \(m=Q\), \(a-7\mu\le\gamma\le.5\).
Take the following first target and number of designated legs.
\[
 (S,\lambda)=\begin{cases}
 (1-t-\gamma-2\mu,1),&\gamma<.46,\\
 (\max(0,.5-\gamma-2\mu),2),&\gamma\geq.46.
 \end{cases}
\]
Write \(s_0=\nu(V)\) for the actual first mass. On \(F\setminus V\) use
target \(t-\gamma-s_0+e+2\mu\) and loss \(e\). The remaining mass exceeds
this nonnegative target by \(\gamma-e-2\mu\ge .38\), covering both tail
alternatives with \(T_F(z)\le .366\). For \(z>e\) in the first alternative,
\(B_F(z)\ge 3z-2e\) and the rejection inequality gives \(B_V(z)<z\),
so \(z\le e+B_{F\setminus V}(z)\). Let \(v_0^\natural\) be the product of
the primes selected on this second pass. Take \(q\) to be its product
with the first divisor and \(r=m/q\). Define \(\sigma,h,v,b\) as in
Section \ref{sec:bilinear}.
The third target is
\[
 b_*=\min(\gamma-h-v-2\mu,\gamma-\sigma-.09160-2\mu).
\]
The two candidates are at least \(.300114\) and \(.303404\), respectively
(\texttt{SAudit.continuous} in \repo). The remaining set \(R_*\) of marks
of \(r\) has \(\nu(R_*)-b_*=\gamma-\sigma-b_*\ge .091602\).
For \(3z+T_F(z)\le H\), the two rejection inequalities and \(H\le t+f\)
give \(z\le f+B_{R_*}(z)\). If a remaining mark \(z_0\) fails both this
test and \(T_{R_*}(z_0)\le .30\), reserve it outside the third divisor.
It has \(z_0\le .09150\) and \(T_{R_*}(z_0)\le .30+z_0\), so the target
still fits. Above \(z_0\) the new tail is at most \(.30\). Below
\(z_0\) the lower mass is unchanged and any tail in the third alternative
drops to at most \(.30+z-z_0<.30\). The greedy test therefore supplies
\(d^\natural\mid r\) with \(b=\log_x d^\natural\in[b_*-f,b_*]\),
also when no reservation is needed. Fix these choices for the modulus
and coefficient box before varying any frequency or coherent class.

\section{The high bilinear estimate}\label{sec:bilinear}

\subsection{Statement on coherent classes}

Let \(\alpha,\beta\) be supported at scales \(M_*,N\) with
\(M_*N\asymp x\) and \(N=x^\gamma\), with divisor and fixed logarithmic-power
bounds. At least one of \(\alpha,\beta\) satisfies \eqref{eq:sw}; the two
possibilities are handled by the two-way interface of Section
\ref{sec:moduli}. The scale \(N=x^\gamma\) is always the original short
factor. Fix a coherent unit system \(a_p\), and let \(a(m)\) denote its CRT
projection. The high estimate gives
\begin{equation}\label{eq:high-bilinear}
 \sum_{m\in\mathcal M}\tau(m)^{B_0}
 \left|\sum_{uv\equiv a(m)\;(m)}\alpha(u)\beta(v)
 -\frac1{\vphi(m)}\sum_{(uv,m)=1}\alpha(u)\beta(v)\right|
 \ll_{A,B_0}xL^{-A}
\end{equation}
for every fixed \(A,B_0\), uniformly in the coherent system and in subfamilies
\(\mathcal M\) of the admitted moduli. The final sieve interface applies this
estimate only to the fixed colouring family \(\mathfrak C_i\).

Write \(\mu_*=10^{-6}\). For each squarefree modulus select \(m=rq\),
\(v_0^\natural\mid q\), and \(d^\natural\mid r\). Put
\begin{align}
&t=\log_xm,\qquad \sigma=\gamma-\log_xr,\qquad h=2t-1+\sigma,\notag\\
&v=\lambda\log_xv_0^\natural,\qquad b=\log_xd^\natural,
\qquad\lambda\in\{1,2\},\notag\\
&u=2t-\gamma+\sigma+v,\qquad P=u+h+v-\gamma,\qquad
 C=u/2+h+v-\gamma.
\label{eq:actual-period}
\end{align}
The admitted range is
\begin{align}
&.515\leq t\leq.538654,\qquad .399993\leq\gamma\leq.5,\qquad
 2\mu_*\leq\sigma\leq.011832,\qquad v-h\geq2\mu_*,\notag\\
&C+(b-P)/2\leq-\mu_*,\qquad C+(u-3b)/4\leq-.000285,\notag\\
&C+(u-b)/4-P/2\leq-.0075.
\label{eq:high-cell}
\end{align}
With \(\delta=\gamma-h-v-b\), these imply \(P\geq.06\) and
\(\delta\geq2\mu_*\). In fact the first of the three final exponents is
\(-\delta/2\). For the selections of Section \ref{sec:moduli}, the second
pass gives \(t-\gamma-s_0+2\mu_*\le\log_xv_0^\natural\le
t-\gamma-s_0+e+2\mu_*\). Substitution in the two branches, with
\(b_*-f\le b\le b_*\), gives \eqref{eq:high-cell}
(\texttt{ExtT.SSelection.period} in \repo). Keep the branches separate
before squaring.
The period is \(u=2t-\gamma+\sigma+v\) throughout.

\subsection{Small primes and the intermediate centre}

Set \(\xi=10^{-10}\), \(Y=\exp(\sqrt L)\), and remove moduli whose
\(Y\)-smooth part exceeds \(x^\xi\). The progression divisor moment of
Polymath8a \cite[Lemma 1.3(iii)]{Polymath8a}, applied to both the progression
and the unit centre, makes this deletion sufficiently small. Rankin's trick
with exponent \(L^{-1/2}\) gives an exponential saving in \(\sqrt L\).

Move all remaining primes below \(Y\) from \(q\) to \(r\), and place
\(r,q,v_0^\natural,d^\natural\) in dyadic boxes of sizes \(R,Q,V_0,D\),
deleting the transferred primes from \(v_0^\natural\) first. Put
\(V=V_0^\lambda\). In each box fix one \(d^\natural\in[D,2D)\) for
each \(r\), independently of \(q\), retaining the original modulus and
\(v_0^\natural\) restrictions. In what follows, evaluate
\eqref{eq:actual-period} on the dyadic lower endpoints
\(m=RQ,r=R,v_0^\natural=V_0,d^\natural=D\). For \(\log_x2\le\xi\)
the changes in \(t,\sigma,v,b\) are at most \(2\xi,2\xi,4\xi,\xi\),
respectively, hence at most \(28\xi\) in any final exponent.
The intermediate centre fixes the original class on
\(r\) and averages over units on \(q\). Its difference from the full unit
centre is \(\Delta_{\alpha_q*\beta_q}(r,a(r))/\vphi(q)\), where the
subscript \(q\) imposes coprimality to \(q\). The sum of \(1/\vphi(q)\)
over \(q\le2Q\) costs \(O(L)\). Polymath8a's auxiliary-coprimality bilinear theorem
\cite[Theorem 2.9 and Lemma 5.6]{Polymath8a} applies because \(2R\) is below
the square-root range. For the SW sequence of scale \(U\), the omitted
absolute mass is \(\ll UL^{O(1)}Y^{-1/2}\) by Cauchy, the divisor
second moment and \(\sum_{p\mid q}U/p\ll UL/Y\). This gives uniform
SW constants after projection on either side.

It remains to compare two global coherent classes on the \(q\)-part, with the
same original class on \(r\). Indeed a uniform unit on the product of the
primes in the \(q\)-family projects uniformly to every \(q\). Denote the
two systems by \(b_1,b_2\). Assign one unit-modulus phase \(z_{q,r}\) to
each admitted pair \((q,r)\) to take the absolute value of the difference,
and put it equal to zero elsewhere. Both terms use that same phase.

\subsection{Two squares and the degenerate axes}

Write \(m\) now for the long variable. Let \(\psi,\chi\) be fixed smooth
nonnegative compactly supported cutoffs equal to one on the respective
scaled supports. Put
\[
 Z(r,m)=\sum_{q\asymp Q}z_{q,r}\sum_n\beta(n)
 \ii_{mn\equiv a(r)\ (r)}
 \sum_{i=1}^2(-1)^{i+1}\ii_{mn\equiv b_i(q)\ (q)} .
\]
The long-side second moment is \(\ll RM_*L^{O(1)}\), so the first
Cauchy--Schwarz step reduces the comparison to
\[
 \Sigma=\sum_{r\asymp R}\sum_m\psi(m/M_*)|Z(r,m)|^2
 \ll_A M_*N\mathcal L\,L^{-A},
\]
where \(\mathcal L=N/R\) in this subsection. Expanding gives two moduli
\(rcq_1,rcq_2\), with \(r,c,q_1,q_2\) pairwise coprime, and a shift
\(n'=n+\ell r\), \(|\ell|\ll\mathcal L\). For signs \(i,j\) we require
\[
 b_i(c)(n+\ell r)\equiv b_j(c)n\pmod c,\qquad
 (n,rcq_1)=(n+\ell r,rcq_2)=1 .
\]
There are at most \(\kappa=(c,\ell)\) admissible classes modulo \(c\),
since \((b_i(c)-b_j(c),c)\mid\ell\) whenever there is a solution.
For \(\ell=0\) the product \(mn\) is in one class modulo
\(P_w=rcq_1q_2\asymp RQ^2/c\). As \(RQ^2\le x^{.70}\), summing the
divisor bound \(x^{1+o(1)}/P_w\) over \(O(R(Q/c)^2)\) triples and over
\(c\) costs \(x^{1+o(1)}\), sufficient since \(\mathcal L\ge x^{\mu_*}\).

For \(\ell\ne0\), let \(\Gamma_w\bmod P_w\) be the CRT class of \(m\),
given by \(a(r)/n,b_i(cq_1)/n,b_j(q_2)/n'\) on \(r,cq_1,q_2\).
Poisson summation in \(m\) gives
\[
 \frac{M_*}{P_w}\sum_{h_1\in\Z}
 \widehat\psi(h_1M_*/P_w)e_{P_w}(h_1\Gamma_w).
\]
At \(h_1=0,c=1\) all four signed terms cancel. For \(c>1\) we have
\(c\ge Y\). With either \(n\) or \(n'\) fixed the congruence restricts
\(\ell\) to one class modulo \(c\). Cauchy in \((n,\ell)\) thus bounds
the sum of \(|\beta(n)\beta(n')|\) by \(NL^{O(1)}(1+\mathcal L/c)\)
for fixed moduli. Including \(M_*/P_w\) and summing the moduli costs
\(\ll M_*NL^{O(1)}(1+\mathcal L/Y)\).

Rapid Fourier decay allows restriction to
\(0<|h_1|\leq H_0\), with \(H_0=\lfloor x^\xi H/c\rfloor\) and
\(H=x^h=RQ^2N/x\asymp RQ^2/M_*\). The second Cauchy step retains the designated divisor
\(d^\natural\) and the selected \(v_0^\natural\)-factors. On each designated
leg \(j\) write \(v_0^\natural=a_jv_j\), with \(a_j=(v_0^\natural,c)\).
When \(\lambda=1\) designate just the second leg and set \(a_1=v_1=1\).
Write \(q_j=s_jv_j\), \(a=a_1a_2\le c^2\), \(w=v_1v_2\), and
\(V'=V/a\asymp w\). The required normalized second square is
\[
 \mathscr S\ll x^{-.9\mu_*}R\kappa(J^2/V')(V')^2cN,
 \qquad J=Q/c.
\]

Before this square is opened, fix one common random two-colouring of all
possible primes of \(q_1q_2\), independently across primes. Give each
prime in that product weight 2 if assigned to its leg and 0 otherwise,
and every unused prime weight 1. The sum of the two local tones is 2, so
this average restores the original coefficient; the surviving weight is
\(2^{\omega(q_1q_2)}\). After the colours are fixed, \(w=v_1v_2\) determines
\(v_1,v_2\), and every shared prime has one fixed owner. This two-colouring
is independent of the 36-owner colouring of the tuple shifts. It fixes
ownership before the second Cauchy square, not after the complete sums have
been expanded.

For fixed \(i,j,c,\ell,a_1,a_2\) and colours, extract \(M_*c/(RQ^2)\).
Use outer variables \(r,s_1,s_2\), class index modulo \(c\), and \(n\).
Put \(\beta(n)\overline{\beta(n')}\) in the first Cauchy factor,
whose square is \(\ll x^{o(1)}R\kappa(J^2/V')N/c\) by the count
\(O(J^2/V')\) of \(s_1,s_2\) and \(c\ll Q\ll N\).
The other squared factor \(\mathscr S\) sums the squared modulus of the
inner \((w,h_1)\)-sum with cutoff \(\chi(n/N)\), keeping the original
weights, masks, phases and bounded ratio \(RQ^2/(cP_w)\) inside.
For fixed \(s_1,s_2\) and class index, normalize the expanded sum over
\(r,w,w'\) by \(R(V')^2cN\).

Put \(g=(w,w')\), \(B=\mathfrak a h_1-\mathfrak b h_2\) with
\(\mathfrak a=w'/g\), \(\mathfrak b=w/g\), and
\(\mathscr L=RQ^2V=x^u\) in the dyadic notation. The actual squarefree
period away from \(c\) is
\[
 l=rs_1s_2[w,w']\asymp\mathscr L/(c^2ag),\qquad
 P_w\mathfrak a=P_{w'}\mathfrak b=cl .
\]
Put \(Z_*=\mathfrak a h_1\Gamma_w-\mathfrak b h_2\Gamma_{w'}\).
For \(p\mid l\) let \((A_p,\tau_p)\) be \((a_p,0)\) on \(r\),
\((b_i(p),0)\) on the first leg and \((b_j(p),\ell r)\) on the second.
The two CRT representatives give the exact local
identity
\[
 Z_*(n+\tau_p)\equiv A_pB\pmod p,
\]
since an absent representative has multiplier zero modulo \(p\) and
shared primes have the same owner. The local phase on \(n+\tau_p\ne0\) is
therefore
\[
 e_p\!\left(\frac{A_pB}{c(l/p)(n+\tau_p)}\right).
\]
If \(p\nmid B\), then \(A_pB\) is a unit, and the phase is nontrivial on the
surviving classes with \(n+\tau_p\neq0\); the other classes remain in the
unit masks. If \(p\mid B\), the additive character is constant; these primes
are put into \(E=(|B|,l)\), and the complete unit mask is expanded by
inclusion--exclusion. The identity, rather than an inference
that \(p\mid B\) makes the phase disappear, determines every local factor.

On \(B=0\) there are at most \(2H_0/\mathfrak b\) frequency pairs, as
\((\mathfrak a,\mathfrak b)=1\). Counting \(O(N/c)\) integers on each
line and dividing by \(cN\) gives \(\ll x^\xi Hag/(c^3V)\).
This is paid by \(v-h\geq2\mu_*-10\xi\), since \(a\le c^2\) and
\(\sum_{w,w'\ll V'}(w,w')\ll(V')^2\log(2+V')\).

For \(B\ne0\), the inclusion--exclusion term for \(e\mid E\) imposes
\(n\equiv-\tau_p\bmod p\) for \(p\mid e\). Together with the selected
class modulo \(c\) this gives \(n_0\bmod ce\). Write \(L'=l/E\).
Poisson summation in \(n\) now gives
\[
 \frac{N}{ce\sqrt{L'}}\sum_{k\in\Z}
 \widehat\chi\left(\frac{kN}{ceL'}\right)\mathcal C_k,
\]
where \(\mathcal C_k\) is the sum of the remaining masked local phases
times \(e_{ceL'}(kn)\) on \(n\bmod ceL'\), \(n\equiv n_0\bmod ce\),
divided by \(\sqrt{L'}\). At \(k=0\) each remaining local sum has
absolute value one by inversion on the units. Thus the separate zero
axis costs, using \(E\le |B|\ll x^\xi HV/(cag)\) and at most \(4H_0^2\)
pairs, \(\ll x^{3\xi+o(1)}H^3/(c^3RQ^2)\le x^{-.20+3\xi+o(1)}\)
in the same normalization, since \(3h<t-.20\).

\subsection{The sheared window and the three errors}

For nonzero \(k\), write
\begin{align*}
 r&=r_0d^\natural,\qquad l=d^\natural l_0,\qquad
 E=E_1E_2,\qquad E_1\mid d^\natural,\quad E_2\mid l_0,\\
 d&=d^\natural/E_1,\qquad M=l_0/E_2,\qquad L'=Md.
\end{align*}
Fix \(s_1,s_2,w,w',r_0,E_1,E_2,e\) and group \(d\) by residue modulo
\(ce\). This fixes \(r\bmod ce\), the indexed line, \(n_0\), and the
coefficients of the phase on \(c\). Use the scales
\begin{align*}
 D'&=D/E_1,\qquad M\asymp\mathscr L/(Dc^2agE_2),\qquad
 \Lambda=\mathscr L/(c^2agE)\asymp MD',\\
 W'&=HV/(cagE),\qquad T'=ce\Lambda/N,\qquad X'=W'T'.
\end{align*}
The smooth tail permits \(0<|k|\le K_0=\lfloor x^\xi T'\rfloor\).
For a sufficiently large fixed \(C_1\), \(X_c=C_1 x^{2\xi}X'\) satisfies
\((\mathfrak a+\mathfrak b)H_0K_0\le E X_c\). Also
\[
 M/X'\asymp x^\delta ag\,E^2/(E_2e)\gg x^\delta,\qquad
 \delta\geq2\mu_*-11\xi,
\]
so \(2X_c<M\). On the second leg \(\tau_p=(\ell r_0E_1)d\), and elsewhere
\(\tau_p=0\). The \(A_p\) are common across \(d\) by coherence. Keep
\((|B|,EMd)=E\) in the window, without requiring \((k,Md)=1\).
The original modulus restrictions and weights are row factors depending
on \(d\). The fixed-class phases and the three frequency restrictions
are independent of \(d\), apart from this joint gcd mask.
Thus the sheared-box estimate from the
182 incidence argument \cite[Lemma 4.1 and Section 8.1]{Astra182} applies
with one common column vector and the original unit masks. Its finite Abel separation pays
only a fixed constant for the two long Fourier weights and one short Fourier
weight, which depend on the row through \(D'/d\). This is the
\texttt{PeriodFront.Window.physical\_window} specialization in \repo.

The unique fourth-order complete-sum input is Input \ref{input:dk}. For odd
\(p\), it is the \(m=4\) case of Polymath8a's Deligne--Katz bound
\cite[Proposition 6.9 and Remark 6.10]{Polymath8a}; the small primes are
handled directly. Composite squarefree moduli follow by the unit CRT lift.
The sheared window gives the three terms
\[
 D',\qquad X_c\sqrt M/D',\qquad \sqrt M,
\]
with no added pointwise Weil term. In particular the bound per fixed
class, including the Poisson factor, is
\[
 \ll x^{4\xi+o(1)}(1+ag/c)\frac{\sqrt{\Lambda}}{T'}D'X'
 \left(\sqrt{D'/X'}+\frac{M^{1/4}}{\sqrt{D'}}
                     +\frac{M^{1/4}}{\sqrt{X'}}\right).
\]
Here \(1+2H_0/\mathfrak b\ll x^\xi(1+ag/c)\), the window loss
\(M^{\xi/2}\ll x^\xi\), and replacing \(X_c\) by \(X'\) costs
\(O(x^{2\xi})\). In the notation
\[
 W=HV,\qquad T=\mathscr L/N,\qquad X=WT=x^P,
 \qquad W\sqrt{\mathscr L}/N=x^C,
\]
restoring the \(ce\) classes and \(O(R/D)\) choices of \(r_0\) and dividing
by \(RcN\) gives the prefactor \(x^C F/E_1\), where
\(F=ce(1+ag/c)/(c^3(agE)^{3/2})\), apart from \(x^{4\xi+o(1)}\).
Relative to the unpeeled bracket (\(D,X,\mathscr L/D\) in place of
\(D',X',M\)), the three ratios multiplied by \(F\) are bounded, up to
fixed factors, by \(2\sqrt g,2,2g^{1/4}\), using \(a\le c^2,\ e\mid E\).
Sum \(E_2,e\) by the divisor bound for each \(r_0,E_1\), retain the
harmonic sum over \(E_1<2D\), and use the preceding mean bound on \(g\).
Consequently the normalized nonzero contribution is bounded by
\[
 x^{4\xi+o(1)}\left(
 x^{C+(b-P)/2}+x^{C+(u-3b)/4}+x^{C+(u-b)/4-P/2}\right).
\]
The dyadic enlargement costs at most \(32\xi+o(1)\). The three inequalities
in \eqref{eq:high-cell} therefore give the asserted bound for \(\mathscr S\).
Taking the second Cauchy square root and restoring \(M_*c/(RQ^2)\)
costs at most \(x^{-.45\mu_*+o(1)}M_*N\kappa/c\).
Now \(\sum_{0<|\ell|\ll\mathcal L}(c,\ell)\ll\mathcal L\tau(c)\),
and \(\sum_{c\le2Q}\tau(c)^3/c\ll L^{O(1)}\) includes both choices of
divisors \(a_1,a_2\mid c\). This proves the required estimate for
\(\Sigma\) and hence \eqref{eq:high-bilinear} after the first Cauchy
square root and the logarithmically many dyadic boxes. Fixed divisor powers
\(B_0\) are recovered by the standard divisor-weight transfer.

\section{The three-smooth estimate and shared sixth traces}\label{sec:trilinear}

\subsection{The admitted three-smooth boxes}

A three-smooth box has
\[
 MN_1N_2N_3\asymp x,\qquad M\ll x^{u_\ell+10^{-6}},\qquad
 N_i\ll x^{.43663},
\]
with \(N_i\geq1\), \(M=x^{m_*}\), \(0\leq m_*\leq u_\ell+10^{-6}\).
The short labels are positive integers at most \(2M\), with coefficients
bounded by fixed powers of the divisor function and \(\log x\). Only rows
\(\ell\leq14\) occur. On the actual modulus family from the fixed colouring,
the desired bound is the analogue of \eqref{eq:high-bilinear} for
\(\alpha_M*\beta_{1,N_1}*\beta_{2,N_2}*\beta_{3,N_3}\), with arbitrary fixed
logarithmic saving and the modulus weight \(\tau(q)^7\).
We treat \(l\geq.499986\) here, the lower cells being covered in
Section \ref{sec:moduli}. The three smooth factors are
the genuinely free axes produced by Section \ref{sec:separation}; their
support enlargement and every derivative seminorm are fixed logarithmic
powers.

The proof uses the three-factor dispersion reduction of Song--Yue
\cite[Lemma 3.32]{SongYue176}, followed by the shared sixth-trace and moving
row estimates \cite[Lemmas 8.25--8.30]{SongYue176}. The finite-exceptional
Type III companion to the 182 argument supplies the exact second Poisson/CRT
formula used here \cite[Equations (11.9)--(12.10)]{Astra182}.

\subsection{The first Poisson reduction}

Let \(q\) be squarefree in a dyadic interval \([Q,2Q)\). For a short
label \(m\) with \((m,q)>1\) both terms of the discrepancy vanish.
Otherwise put \(A=a_q/m\) on the units. For
\(\chi=e_q\), define
\[
 r(h)=\sum_{u\in(\Z/q)^\times}\chi(hu),\qquad
 S(A;h,k,l)=\sum_{u,v\in(\Z/q)^\times}
 \chi(hu)\chi(kv)\chi(lA/(uv)).
\]
The finite sum accompanying three Poisson transforms is
\[
 S(A;h,k,l)-\frac{r(h)r(k)r(l)}{\vphi(q)}.
\]
If any of \(h,k,l\) is the integer zero, permutations of the unit variables
show that this centred expression vanishes exactly. These terms are removed
before any square is opened.

For the remaining terms all three coordinates are nonzero integers. Put
\(N=N_1N_2N_3\), \(H_0=Q^3/N\), and truncate at
\(0<|h_i|\leq L_i=x^{\eps/2}Q/N_i\), with \(\eps=10^{-8}\). The
Ramanujan-sum bound \(|r(h)|\leq(q,h)\) gives
\(\sum_{0<|h|\leq L_i}|r(h)|\leq2L_i\tau(q)\) by divisor expansion.
Including \(N/q^3\), the unit-average term for each \(q,m\) is therefore
\(\ll x^{3\eps/2+o(1)}/\vphi(q)\), or \(Mx^{3\eps/2+o(1)}\) in total.
The smooth tails have
arbitrary negative power saving.

Write \(b_i\) for the complete part of \(|h_i|\) supported on primes
dividing \(q\), and set
\[
 P=b_1b_2b_3,\qquad b=\rad P,\qquad A_b=\prod_i\rad b_i.
\]
The removed local factor depends only on the triple and has size at most
\(A_b/b^2\). This is the content of Input \ref{input:removed}: its
\texttt{size} field is the displayed bound, and its \texttt{local\_value}
field is the exact local Fourier identity. The surviving coherent unit is
\[
 a_p^\dagger=a_pP/b^3\pmod p,
\]
and the remaining rank-three trace has argument
\((a_q/m)(P/b^3)\ell\), where the free \(\ell\) denotes a frequency
product (the subscripts on schedule entries still denote the fixed row),
\[
 \ell=\prod_{i=1}^3(h_i/b_i)\ne0.
\]
At every surviving prime, \(\ell\) and \(a_p^\dagger\) are units. The
coefficient and modulus signs stay inside the same signed sum. Thus the
rank-three Kloosterman argument is used only for nonzero reduced
three-frequencies, with the initial zero coordinates already treated.

\subsection{The second Poisson and the moving rows}

On each original modulus choose the two disjoint divisors specified
below, before reading the frequencies. Now fix the ordered triple \((b_i)\).
Remove from the first divisor its intersection with \(b\), obtaining
\(s\), and write \(q_0=q/b=rs\). Subdivide \(q,s\) into intervals of
ratio \(\sqrt2\). Write \(s\asymp V\), \(S=x^{s_\ell}\), so \(V\leq S\)
when the reference is an actual \(s\). For fixed \(b_i\) supported on
\(q\), the condition that these are the complete parts is exactly
\(b_i\mid h_i\) for all \(i\) and \((\ell,q)=1\).

The three smooth Fourier weights, including \(N/q^2\) after removal,
are separated by Fourier inversion in \(q/Q\) with a fixed smooth
cutoff on that interval. Two integrations by parts give a common
majorant \((Q/H_0)(\log x)^{O(1)}(1+|\xi|)^{-2}\), since each
\(y^j\widehat\beta_i^{(j)}(y)\) for \(0\leq j\leq2\) is logarithmically
bounded for the rescaled smooth profiles. For each \(\xi\) the phase
\(e^{2\pi i\xi q/Q}\) multiplies the original signed modulus coefficient
independently of \(\ell\). The multiplicity of each nonzero product is
at most \(4\tau_3(|\ell|)\). Put \(H_b=x^{3\eps/2}H_0/P\).
Cauchy in \(\ell\) and then in \(s\), using \(\sum_{s\asymp V}1/s\ll1\),
gives the factor \(\sqrt{H_b}\) and the square root of
\[
 T_2=\sum_s s\sum_\ell\psi_{H_b}(\ell)
 \left|\sum_{\substack{r\\(\ell,rs)=1}}\eta_{r,s}
 \sum_{(m,brs)=1}\alpha_m\Kl_3(a^\dagger\ell/m;rs)\right|^2 .
\]
Here \(\psi_{H_b}\) is a nonnegative smooth majorant on the product
range and \(\eta_{r,s}\) retains the original modulus restrictions and
phases. The condition \((\ell,b)=1\) was common and can be dropped
on the positive square. Write \(g=(r,r')\), \(r=gu,\ r'=gv,\ w=gs\).
Then \(s,g,u,v\) are pairwise coprime. The second Poisson transform produces the exact CRT
product in Input \ref{input:crt}. The right outer leg uses the negative
frequency followed by overall conjugation. The zero-frequency kernel and all
unit coprimality conditions are retained. The formal assembly uses this
finite DFT identity directly.

Set \(Q_0=Q/b\), where \(Q\) now denotes a reference modulus in the
occupied interval. This changes scale bounds only by fixed factors.
At \(c=0\), the outer transforms are \(\mu(u)/u\) and \(\mu(v)/v\). With
\(D=mu^3-nv^3\), divisor expansion for \(D\ne0\) and the cube parametrization
for \(D=0\) give
\[
 T_{2,0}\ll x^{o(1)}H_bQ_0(M^2+MS).
\]
In exponent formulas only, \(q,m,s\) denote the logarithms to base \(x\)
of \(Q,M,S\) respectively, and \(H_0\asymp Q^3M/x\).
After the original normalization, the two central exponents are
\[
 m+3q/2-1,\qquad (m+3q+s)/2-1,
\]
with the common divisor cost \(A_b/(Pb^{5/2})\).

For \(c\ne0\), fix its sign and a shell \(|c|\asymp C\). Put \(e=(c,w)\),
\(e_s=e/(e,g)\), \(c_0=c/e\), \(f=(u,c)\), and at fixed \(s,g,e\) group by
\((ku,kv)\bmod w\), where \(k=c/e\) modulo \(w/e\) and \(k=1\) modulo \(e\).
The shared matrix is fixed within each group. In the convention
\(|X^*LY|\), \(L\) is the entrywise conjugate of the shared kernel,
with unchanged sixth trace. The first column has entries
\[
 X_m=\alpha_m\ii_{(m,bw)=1}(-1)^{\omega(f)}f^{-3/2}
       \ii_{(m,f)=1}\,t_{u/f}(\zeta,m),\qquad
 \zeta_p=\frac{-a_p^\dagger v}{cw^2(u/p)^2}\quad(p\mid u/f),
\]
where \(t_d\) is the product of the corrected columns of
Input \ref{input:sydivisor}. The right column \(Y\) interchanges \(u,v\)
and uses \(-c\). The common short coefficient
and \((m,bw)=1\) are removed by a Hilbert--Schmidt ideal inequality. The
individual \((m,u/f)=1\) conditions stay in their zero-extended rank-two
columns. Only after fixing \(f,f'\) is the common mask \((m,ff')=1\)
enlarged in a positive sixth moment.

\subsection{The sector variables and direction count}

Put \(W=gV\), \(U=Q_0/W\), \(H=U/W\), \(Z=U^2/W\), and
\(C_0=C/e\). Give the groups (including the \(s\)-index) mass
\(H^2/(VU^2)\) each and set
\[
 F=\frac1{C_0H^2}\sum_{\text{samples in the group}}XX^*,
 \qquad d_e=\int\tr(F^2).
\]
Thus the sum of squared row inner products is divided by
\(VU^2C_0^2H^2\). For two samples of one group write \(f'=(u',c')\) and define
\[
 \Gamma=(u,u'),\quad A_1=u/\Gamma,\quad A_2=u'/\Gamma,\quad
 t=(|c_0|,|c'_0|),
\]
\[
 a=|c_0|/t,\qquad a'=|c'_0|/t,\qquad D_0=C_0/t.
\]
The two group congruences give integers
\begin{equation}\label{eq:hz-definition}
 h=\frac{aA_1-a'A_2}{w/e},\qquad
 z=\frac{A_2v-A_1v'}{w}.
\end{equation}
These are the \(h,z\) in the three disjoint sectors.

On \(z=0\), coprimality gives \(u=u'\) and \(v=v'\), and \(c=c'\pmod w\).
The sector cost is
\[
 x^{o(1)}M^2(1+C/W)/(e_sC_0H^2).
\]
On \(h=0,z\ne0\), coprimality gives \(a=A_2\) and \(a'=A_1\), hence
\(D_0\Gamma\asymp U\). Write \(v=v_0+A_1j,\ v'=v'_0+A_2j\).
Complete the positive square over \(O(1)\) periods modulo \(\Gamma\)
before expanding the labels \(m,n\). At \(p\mid\Gamma\) with
\(p\nmid tmnz(m-n)\), the two roots are distinct since
\(A_2v_0-A_1v'_0=wz\), and \(m\ne n\bmod p\) separates the two
slopes at each root. Input \ref{input:fkm} supplies the \(K\sqrt p\)
bound there, with Input \ref{input:weil} controlling the corrections.
Primes dividing \(t\) have scalar columns, and nonunit labels at
active primes give zero. Using the trivial bound at the remaining
exceptional primes gives \(O(\Gamma Mx^{o(1)})\) for equal labels
and \(O(x^{o(1)}\sqrt{\Gamma(\Gamma,z)(\Gamma,m-n)})\) per unequal
pair. Summing by divisors over nonzero differences and
\(0<|z|\ll D_0H\), as in \cite[Lemma 8.30]{SongYue176}, gives
\[
 x^{o(1)}(M+M^2\sqrt{C_0/U})/(C_0H).
\]

For \(hz\ne0\), define
\[
 r_1=(a,A_2),\qquad r_2=(a',A_1),\qquad r_0=r_1r_2,
\]
\[
 D=(A_1A_2,taa'),\qquad q=A_1A_2/D.
\]
The reduced direction of a moving row is
\begin{equation}\label{eq:reduced-row-direction}
 \frac{(h/r_0)z}{(a/r_1)(a'/r_2)}\pmod q.
\end{equation}
The actual pair of unit row parameters determines this residue. Indeed,
on \(p\mid(q,A_1)\) substitute \(v=wz/A_2\) and
\(1/w=-h/(ea'A_2)\) modulo \(p\), and on \(p\mid(q,A_2)\) use
\(v'=-wz/A_1\) and \(1/w=h/(eaA_1)\). The remaining factors depend
only on the fixed outer pair, sign, \(t,e\) and coherent units.
Here \(r_0\mid h\) and \(D/r_0\mid ff'\). Let \(N_{\rm mult}\)
count samples of ordered pairs in each reduced residue, summing over
the groups at fixed \(u,u',t,f,f'\). Then
the determinant-\(q\) lattice count of
\cite[Lemma 8.29, proof of the moving-row density bound]{SongYue176} gives
\begin{equation}\label{eq:moving-density}
 \|N_{\rm mult}\|_{3/2}\ll
 (D_0^2Z)^{2/3}\Gamma^{1/3}
 (1+D_0^3eUff'/W^2)^{1/3}x^{o(1)}.
\end{equation}
Refining the residue variable to the two actual row parameters only
decreases this norm. We use the sixth-moment branch of the subsequent
estimate.

\subsection{Primitive sixth trace and zero-frequency compression}

For each \(w\), fix the subsets of short labels coprime to \(w\)
before averaging over the two physical units. The labels lie in
\([1,\lfloor2M\rfloor]\). With \(r=w/e\leq x^2\) and
\(\Lambda=\litLoss(x)\), Input \ref{input:syphysical} gives the
primitive physical-dilation average
\begin{equation}\label{eq:primitive-sixth}
 \operatorname{physicalMean}_r(\operatorname{primitive})
 \leq \Lambda(r^3M^4+r^2M^6)
\end{equation}
for the sixth trace on squarefree \(r\). The two physical dilations are,
up to fixed units, \(j/i^2\) and \(i/j^2\). The map has Smith invariants
\(1,3\), and nonnegativity of the sixth trace permits enlargement to all unit
class labels.

The local geometric inputs behind \eqref{eq:primitive-sixth} are the
fixed-column identity and independent-dilation theorem of Song--Yue
\cite[Lemmas 8.14--8.24 and A.20--A.22]{SongYue176}. Their uniformity uses
quantitative sheaf theory \cite[Theorems 6.8, 6.15, 6.23 and Section 7]{QST},
Weil II \cite[Theorems 3.3.1, 3.4.1(ii)--(iii), and Variante 3.4.9]{DeligneWeilII}, the conductor
semicontinuity of Laumon \cite{LaumonSwan}, and the local Fourier results of
Katz, Fu, and Laumon \cite{KatzGKM,KatzLaumon,FuLocalFT,LaumonFT}. The
present argument uses these as literature inputs at exactly the scope stated
in Appendix \ref{app:inputs}.

The zero-frequency Schatten compression is a separate step in the moving-row
argument \cite[Lemma 8.30 and its zero-frequency block estimate]{SongYue176}.
At a prime \(p\mid e\), the multiplier is
\(p\ii_{n=t_pm}-\kappa_p\), with \(t_p\) a cubed unit and
\(\kappa_p=1+p^{-1}+p^{-2}\). Two block pinching
estimates give
\[
 \sum_{a,b'}\|1_aB1_{b'}\|_6^6\leq\|B\|_6^6.
\]
Each matched block is selected with probability at most \(3/(p-1)\).
CRT makes this average independent of the primitive one. The sixth-power
cost is at most
\(\prod_{p\mid e}(\kappa_p+p(3/(p-1))^{1/6})^6\ll e^5x^{o(1)}\).
Since \(e_s\mid s\), there are \(O(V/e_s)\) choices of \(s\).
Using \(H^2\vphi(w)^2/U^2\ll1\) for the group mass and counting the
\(O(VU^2C_0/e_s)\) samples gives
\[
 \int\tr((LL^*)^3)\ll
 \Lambda W^3e^2M^4(1+eM^2/W)x^{o(1)}/e_s,\qquad
 \int\tr F\ll Mx^{o(1)}/e_s.
\]

\subsection{Selected divisors on the actual moduli}

We use only two prescribed targets at the selection step of
\cite[Lemma 8.30]{SongYue176}. For the original squarefree modulus,
the gate of Section \ref{sec:moduli} and the row inequalities give
disjoint divisors \(s_*,D_*\) with
\[
 Sx^{-\delta_1}\leq s_*\leq S,\qquad
 M^{6/7}x^{-\delta_2}\leq D_*\leq M^{6/7}.
\]
Here \(\delta_1\) is the first width of \eqref{eq:loss-envelopes},
and \(\delta_2\) is specified below. This is the two-target conclusion
of \texttt{ExtT.sixth\_selection} \repo, with reserved threshold \(A=0\)
and \(6m_*/7<l-s_\ell\). In particular no third-order dense-divisibility
hypothesis is needed. We have \(s=s_*/(s_*,b)\). Since the original
modulus is \(bsgu\) and \((D_*,s)=1\), removing common factors gives
\(D_{\rm sel}=D_* /(D_*,bgf)\mid u/f\) and
\begin{equation}\label{eq:selected-range}
 M^{6/7}/(bgfx^{\delta_2})\ll D_{\rm sel}\ll M^{6/7}.
\end{equation}
At fixed \(b,g,f\) and scale, choose one such witness for each
projected modulus \(u/f\) in the family, even if several original
samples project to it. The displayed range implies
\begin{equation}\label{eq:selected-divisor-cost}
 D_{\rm sel}^{-1}+(D_{\rm sel}/M)^6
 \ll bgfx^{\delta_2}M^{-6/7}.
\end{equation}
This choice is independent of the short labels and of the opposite
row in the enlarged product. Split by \(L\leq D_{\rm sel}<2L\) with
dyadic \(L\leq M\). The same bound holds for \(L^{-1}+(L/M)^6\)
up to a factor two.

At fixed \(f,f'\) enlarge the nonnegative complete sixth moment to the
product of the two projected families. Expanding its six labels, still
with the common mask \((m,ff')=1\), gives a pairing of the two sums
of \(k_q\) from Input \ref{input:sydivisor}. Apply Cauchy to that
pairing before enlarging each sum of squares to the full short interval.
For each family apply Input \ref{input:sydivisor} with \(F=f\) or \(f'\)
and \(U\) an actual outer factor in the shell. The ratios of outer
factors are at most two by the two \(\sqrt2\)-intervals. Dyadic
recombination costs \(O(\log^2(2M))\). Thus with
\(B_*=bgx^{\delta_2}M^{-6/7}\) the resulting bound is
\[
 \text{complete sixth moment}\ll \Lambda x^{o(1)}ff'\,U^2[U^2M^3+UM^6B_*].
\]
H\"older with \eqref{eq:moving-density} takes the cube root of this
bound. Summing over outer pairs uses
\[
 \sum_{u,u'\asymp U}(u,u')^{1/2}\ll U^2x^{o(1)}.
\]
The two factors \((ff')^{1/3}\) are absorbed by the squared row
scalar \((ff')^{-3}\). Summing \((C_0/t)^{4/3}\) over \(t\geq1\)
and dividing by \(VU^2 C_0^2 H^2\), with \(VH^2=Z/g\), gives
\[
 d_e^{(hz\ne0)}\ll\Lambda^{1/3}x^{o(1)}
 g(W/C_0^2)^{1/3}\big[M+M^2(B_*/U)^{1/3}\big]
 (1+C_0^3eU/W^2)^{1/3}.
\]
These are the last four columns of Table \ref{tab:eight-densities}
after using \((1+y)^{1/3}\leq1+y^{1/3}\). The first four come from the
two degenerate sectors, discarding \(1/e_s\leq1\) on \(z=0\).

Finally \(\sum\|L^*X\|^2=C_0VU^2\int\tr(FLL^*)\), where the sum
runs over the original samples. Apply
\((\tr(FLL^*))^3\leq\tr((LL^*)^3)\tr(F)\tr(F^2)\)
(Schatten H\"older and interpolation), then scalar H\"older, and
Cauchy with \(\|Y\|^2\ll Mx^{o(1)}\).
Put \(K_0=xPU/(bQ^2M)\), \(K'=x^{-3\eps/2}K_0\), and
\(r_C(K)=(C/K)(1+C/K)^{-3}\). Including \(s\sqrt{uv}\ll VU\)
and the Poisson weight \(\ll r_C(K')/C\), the shell contributes
\[
 |T_{2,g,e,C}|\ll\Lambda^{1/6}x^{o(1)}
 V^2U^3\sqrt W M r_C(K')e^{-2/3}e_s^{-5/6}
 \big[M^2(1+eM^2/W)d_e\big]^{1/6}.
\]
We relax \(e^{-2/3}\) to \(e^{-1/2}\) and use
\(r_C(K')\leq x^{3\eps/2}r_C(K_0)\) before taking the square root.

\subsection{Moving-row exponents and common-factor stripping}

Write \(\mathsf A,\mathsf B,\mathsf P,\mathsf G,\mathsf E,\mathsf E_s\) for
the respective \(\log_x\)-exponents of \(A_b,b,P,g,e,e_s\).
For the exponent calculation use an actual modulus and its matching
first divisor, so \(Q=bsgu\) and \(V=s\) in integer notation.
Hereafter \(s=s_\ell\), \(q=\log_x Q\), \(m=\log_x M\),
\(c=\log_x C\), \(z=\log_x(C/K_0)\). Since
\(s-\delta_1-\mathsf B\leq\log_x V\leq s\), put
\[
 v=\max(s-\delta_1,\log_x V),\qquad
 \mathsf L=v-\log_x V\in[0,\mathsf B].
\]
Only the clipped \(v\) is used in the schedule test. The actual
exponent of the first divisor after removal is \(v-\mathsf L\).
Define
\[
 U'=q-v-\mathsf B+\mathsf L-\mathsf G,\qquad
 W'=v-\mathsf L+\mathsf G,
\]
\[
 c=1+U'-2q-m+\mathsf P-\mathsf B+z.
\]
The total prefactor is \(QA_b\sqrt{H_b}/(xH_0b^2)\), followed by the square
root of the moving-row term. Since \(r_C(K_0)\leq x^{\min(z,-2z)}\),
the normalized exponent for a density column \(D\), before the two
truncation losses and the factors \(\Lambda^{1/9}x^{o(1)}\), is at most
\begin{align}
\mathcal E={}&q-\frac12+\mathsf A-\frac72\mathsf B-\frac{\mathsf P}{2}
 -\frac{v-\mathsf L}{4}-\frac54\mathsf G
 +\frac{\min(z,-2z)}2-\frac{\mathsf E}{4}-\frac{5\mathsf E_s}{12}\notag\\
&+\frac{2m+\mathsf R+D}{12},
\label{eq:peeled-normalization}
\end{align}
where \(\mathsf R=0\) or \(\mathsf R=\mathsf E+2m-W'\).
The eight density columns are listed in Table \ref{tab:eight-densities},
with \(U,W,c\) denoting \(U',W',c\) above, \(B,G,E\) denoting
\(\mathsf B,\mathsf G,\mathsf E\), and \(d=\delta_2\).

\begin{longtable}{l|l}
\caption{The eight exponents before the outer twelfth root.}
\label{tab:eight-densities}\\
\toprule
Column&$D$\\
\midrule
\endfirsthead
\toprule
Column&$D$\\
\midrule
\endhead
hit1&$2m-(c-E)-2(U-W)$\\
hit2&$2m+c-W-(c-E)-2(U-W)$\\
flat1&$m-(c-E)-(U-W)$\\
flat2&$2m-(c-E)-(U-W)+((c-E)-U)/2$\\
short1&$G+m+(W-2(c-E))/3$\\
short2&$G+m+((c-E)+E+U-W)/3$\\
selected1&$G+2m+(B+G+d-6m/7-U)/3+(W-2(c-E))/3$\\
selected2&$G+2m+(B+G+d-6m/7-U)/3+((c-E)+E+U-W)/3$\\
\bottomrule
\end{longtable}

For each column, define
\begin{align}
\mathrm{paid}={}&\frac{14}{9}\mathsf B+
 \frac{17}{36}(\mathsf P-\mathsf A)+\frac56\mathsf G
 +\frac5{12}|z|+\frac1{12}\mathsf E+\frac5{12}\mathsf E_s.
\label{eq:paid-exponent}
\end{align}
The inequalities \eqref{eq:sixth-shape} and the two width bounds below
give \(\mathcal E\leq-.000025-\mathrm{paid}\) for all sixteen choices
of column and \(\mathsf R\). Specifically, apply
\texttt{RoughContinuous.continuous} and \texttt{ExtV.term\_le} \repo
with \(l\leq q\leq l+4\mu\), \(s-\delta_1\leq v\leq s\),
\(0\leq\mathsf A\leq3\mathsf B\) and \(\mathsf P\geq\mathsf A\).
The last inequalities follow prime by prime from the definitions of
\(A_b,P,b\). Before the final square root,
the sums in \(g,e\) contain the factor
\[
 g^{-5/3}e_{\rm raw}^{-1/6}e_s^{-5/6}.
\]
Here \(e_{\rm raw}=(c_{\rm raw},w)\). Sum \(e_{\rm raw}/e_s\mid g\)
first, then sum \(1/e_s\) harmonically. In particular \(g^{-5/3}\)
is summed inside the square root. The removed divisors also supply summable factors
\(b^{-14/9}\) and \((P/A_b)^{-17/36}\), while the frequency shells have
geometric decay in \(z\).

The two truncation retreats cost \(3\eps/4+3\eps/4=3\eps/2\) in the final
exponent. With \(\eps=10^{-8}\), the remaining fixed saving is
\[
 \mathfrak s=25\cdot10^{-6}-3\eps/2=0.000024985.
\]
The formal loss parameter is
\[
 \mathrm{eps}=\mathfrak s/32=7.8078125\cdot10^{-7},\qquad
 \litLoss(x)=x^{\mathrm{eps}/100}=x^{7.8078125\cdot10^{-9}}.
\]
Every uniform \(x^{o(1)}\) majorant used in the two cited physical estimates
is bounded above by this fixed \(\litLoss(x)\) eventually. The direction is
from a subpower majorant to the explicit fixed power, which is then used in
the exponent checks. No fixed negative exponent is replaced by an
unspecified \(x^{o(1)}\) saving.

The first shared-factor target is \(s=s_\ell\); the second target is
\(6m/7\), where \(m=\log_xM\leq u_\ell+10^{-6}\). The first loss is at most
\((H_\ell-l)/3+4\mu\). The two bounds entering the second width are
\[
 E_0=\max((H_\ell-l)/2+4\mu,\ s+6u_\ell/7+.15-l+4\mu),
\]
\[
 E_2=.45750+\min(6u_\ell/7,.366-s)-l+4\mu .
\]
Take \(\delta_2=\max(E_0,E_2)\) if \(6m/7<.366-s\), and
\(\delta_2=E_0\) otherwise, including equality.
The losses from Inputs \ref{input:syphysical} and \ref{input:sydivisor}
after the final square root are at most
\(\Lambda^{1/12+1/36}=\Lambda^{1/9}\). Divisor bounds on unbounded
shells may be taken with loss \(x^{\mathrm{eps}(1+|z|)}\), since their
arguments are polynomial in \(x\) and \(1+C\). The \(|z|\)-term is
absorbed by the displayed shell decay. More precisely,
\texttt{PreDiv.price\_slice} \repo bounds each occupied interval pair
for fixed \((b_i)\), including both central terms, by
\(x^{1-\mathfrak s/2} b^{-14/9}(P/A_b)^{-17/36}\) before normalization.
The interval pairs number \(O(\log^2 x)\), and summation over the
ordered triples converges by the primewise geometric series in the
excess valuations. This restores the three-smooth
estimate on every admitted box, with its original smooth coefficients,
coherent unit centre, and fixed divisor weights.

\section{Unified separation of the three original colours}\label{sec:separation}

The tricolour expansion requires two grids. A coarse multiplicative grid
chooses the anchors. A finer grid freezes every condition that crosses a
final convolution group, including the coarse-box indicators. We keep the
signs, factorial multiplicities and integer weights, and account for
replacing a scalar coefficient by its value at a representative.

\subsection{Coarse anchors and free cofactors}

Fix one row and write \(L=\log x\). Let \(P\) be the specified prime product,
with \(P=\prod_{p\in T}p\) in \(R_3\) of \eqref{eq:three-colour-remainder}
and \(P=1\) for the positive-index single tests, and put
\(\varpi=t_x(P)\). The three original colours are \(X_1,X_2,X_3>1\), with
\(x_i=t_x(X_i)\) and
\[
 \theta_F=\varpi+x_1+x_2+x_3=1+O(L^{-1}).
\]
All original scalar coefficients and signs are denoted collectively by
\(c_\chi\); no absolute value is substituted for \(c_\chi\).

Fix \(\eps_0=10^{-8}\) and logarithmic parameters \(D_0,D\). The two grid
widths are
\[
 \eta_0=L^{-D_0},\qquad \eta=L^{-D},\qquad
 \eta\ll\eta_0<\eps_0.
\]
The parameter \(D_0\) is fixed first, and \(D\) is chosen at the end of the
error account. Both grids have fixed logarithmic-power cardinality.

The coarse index records the number and ordered bins of the specified
primes, the bin of \(P\), and those of the three original integers.
Take the lower endpoints as representatives, with \(P=1\) in its own
box. For \(R_0=\lceil L^{D_0}\rceil\) use bins of relative width at
most \(2/R_0\). Before expanding the three roughness indicators, retain
an index if it has a squarefree witness in \(I_i(x)\) with all three
indicators equal to one, nonzero original scalar, and no divisor within
relative distance \(44/R_0\) of a fixed hard threshold listed below.
Freeze \(c_\chi\) at one such witness, taking zero for an unoccupied index.
There are at most eleven prime labels on the original rough support.
Since \((1+2/R_0)^{11}\leq1+44/R_0\) for \(R_0\ge44\), all hard
comparisons agree away from these boundaries. In particular \(PX_j<x^a\)
on the entire retained bin for every \(j\). The piecewise Lipschitz
coefficients change by \(O(1/R_0)\) there. Counting the divisor choices,
the error at a squarefree \(m\) is
\[
 \ll \tau(m)^4\bigl(R_0^{-1}+\ii_{\text{hard boundary}}(m)\bigr).
\]
Here the boundary test concerns divisors of \(m\) itself. The original
roughness indicators are still present in this comparison.

The indicator
\(1_{P\in C_P}\) always remains in the same final convolution factor as the
actual \(P\): in the anchor group at first crossing, in the complementary
group for direct pairing, and in the short coefficient
\(Pd_1d_2d_3\) in the three-smooth case. The threshold uses
\(P^\flat\). The fine grid subsequently freezes the coarse indicator and
pays its moving-endpoint cost.

For each coarse colour box, use the largest other complete original colour
as anchor. With representatives in the coarse boxes, define cyclically
\begin{equation}\label{eq:frozen-anchor}
 B_1=\frac{x^a}{P^\flat\max(X_2^\flat,X_3^\flat)},\quad
 B_2=\frac{x^a}{P^\flat\max(X_1^\flat,X_3^\flat)},\quad
 B_3=\frac{x^a}{P^\flat\max(X_1^\flat,X_2^\flat)},
\end{equation}
with \(P^\flat X_j^\flat<x^a\) for every anchor factor.
The first-crossing identity is exact for every real threshold, so
\[
 \Phi_\lambda(X_i)=C_i(X_i)+U_i(X_i)
\]
is still an identity of the original function. It does not require
\(B_i=x^a/(PX_j)\), and it does not make the weight depend on \(Q\) or a
coherent class. Once crossing occurs, the expansion stops and the other
unread colours remain complete. Writing \(\Phi_i=\Phi_\lambda(X_i)\), the full
ordered expansion is
\begin{equation}\label{eq:four-stopping-columns}
 \Phi_1\Phi_2\Phi_3
 =C_1\Phi_2\Phi_3+U_1C_2\Phi_3+U_1U_2C_3+U_1U_2U_3,
\end{equation}
with \(C_i=C_i(X_i)\) and \(U_i=U_i(X_i)\). The first three columns retain
the complete \(\Phi_\lambda\) on every axis not yet read. Only the last
column enters the all-uncrossed analysis below. The actual crossing group
and the frozen-threshold reading differ by \(O(\eta_0)\) in exponent,
leaving the fixed bilinear retreat intact.

If all three colours fail to cross, write the integer factorization
\[
 X_i=d_iw_i,\qquad d_i<B_i,
\]
where \(d_i\) is the selected squarefree small-prime product with its
original Möbius sign and \(w_i\) is completely free. Put
\(\delta_i=t_x(d_i)\). Every gate involving the short integer is expressed
with \(\delta_i\), while the integer stopping gate remains \(d_i<B_i\). Then
\[
 \delta_i<a-\varpi-x_j+O(\eta_0),
\]
and choosing the larger comparison colour gives
\[
 2(a-\varpi-x_j)\leq x_i-\lambda-\varpi-(\theta_F-1)+O(\eta_0).
\]
Consequently the free exponent
\(\kappa_i=t_x(w_i)=x_i-\delta_i\) satisfies
\begin{equation}\label{eq:free-axis}
 \kappa_i>\frac{x_i+\lambda+\varpi}{2}-O(\eta_0)
 >\lambda-O(\eta_0),
 \qquad \kappa_i\leq x_i<a-\varpi.
\end{equation}
For large \(x\), \(\kappa_i>\lambda/2\) and \(\kappa_i<.43663\). The free
cofactor has no residual roughness, primality, or resonance indicator.

\subsection{Direct pairing and frozen backfill}

On the free axes use the smooth geometric partition of the 186 argument.
For \(R=\lceil L^D\rceil\), let \(\theta=1+1/R\), \(W_j=\theta^j\).
If \(\sigma\) is the smooth transition from 0 to 1 on \([0,1]\), use
\(\sigma(1+\log_\theta(w/W_j))-\sigma(\log_\theta(w/W_j))\)
for \(0\le j\le\lceil\log_\theta(2x)\rceil\). These nonnegative
weights telescope to 1 on \(1\le w\le2x\) and have logarithmically
bounded rescaled derivatives. For each triple of centres keep a short
label \((T,d_1,d_2,d_3)\) precisely when some triple of integers in the
three nonzero supports rejoins it in the coarse bins and shifted window.
The signed short coefficient retains all such labels, including distinct
representations of the same short integer. The operations below refer to
the centre exponents, which differ from the corresponding \(\kappa_i\)
by \(O(\eta/L)\).
\begin{enumerate}
\item If some pair satisfies
\(\kappa_i+\kappa_j\in[a-2\eps_0,1-a-2\eps_0]\), pair \(w_iw_j\) directly.
The whole cell remains in the fixed bilinear retreat.
\item If the first feasible pair in the fixed order has
\(\kappa_i+\kappa_j<a-2\eps_0\), use backfill.
\item If every pair has \(\kappa_i+\kappa_j>1-a-2\eps_0\), retain three
smooth axes.
\end{enumerate}
Use the first direct pair in a fixed order whenever available. This
choice is made once per smooth box, so overlapping boxes retain their
partition weights.

In fact the second alternative is empty for our anchors. At a witnessing
point for a kept label let \(\{i,j,k\}=\{1,2,3\}\). Both
\(d_iPX_j\) and \(d_iPX_k\) are at most \(4x^a\), by the maximum in
\eqref{eq:frozen-anchor} and the two coarse-bin ratios. The same holds
with \(i,j\) interchanged. If the two centres have product below \(x^a\),
then \(w_iw_j<4x^a\). Consequently
\[
 \begin{aligned}
 x^4&\le P^2(PX_iX_jX_k)^4\\
    &=(d_iPX_j)(d_jPX_i)(d_iPX_k)^2(d_jPX_k)^2(w_iw_j)^3\\
    &<(4x^a)^9,
 \end{aligned}
\]
which is impossible eventually since \(4-9a\ge .07042\).
This is the argument of \texttt{PreUX.kept\_no\_fill} and
\texttt{PreUX.kept\_cases} \repo. The next paragraph records the
conditional backfill rule only. No estimate from it is charged here.

For backfill, let \(W_i,W_j\) denote the representatives of the two free-axis
cells and set
\begin{equation}\label{eq:backfill-threshold}
 B_{ij}=\frac{x^{a-\eps_0}}{W_iW_j}.
\end{equation}
Read the primes of \(d_id_j\) in increasing order, first in colour \(i\) and
then in colour \(j\), stopping at the first crossing of \(B_{ij}\). Since
\[
 W_iW_j<x^{a-2\eps_0+O(\eta)},\qquad
 B_{ij}>x^{\eps_0-O(\eta)}>1,
\]
the process starts from the empty product. The prefix before stopping may
be empty, and empty prefix or suffix is interpreted as 1.

If stopping occurs in colour \(i\), write
\[
 d_i=e_ir_0f_i,\qquad
 \mu(d_i)=\mu(e_i)\mu(r_0)\mu(f_i),
\]
where \(e_i\) is the prefix, \(r_0\) the last prime, and \(f_i\) the suffix.
Assign \(e_ir_0\) to the group containing \(w_iw_j\), and leave \(f_i\) in the
short group. If colour \(i\) is exhausted first, assign all of \(d_i\) to
that group and apply the same splitting in colour \(j\). The original colour
labels distinguish equal numerical primes in different colours.

The first-crossing gate is
\begin{equation}\label{eq:backfill-same-side}
 e<B_{ij}\leq er_0.
\end{equation}
Both \(e\) and \(r_0\) belong to the free-axis group. Thus
\eqref{eq:backfill-same-side} is retained as an exact same-side condition.
The gate for exhausting the first colour likewise reads only the complete
\(d_i\) already assigned to that side. No thin-box approximation and no
multiplication by the number of fine boxes is charged to this gate.

Before backfill,
\[
 d_id_jW_iW_j=X_iX_j(1+O(\eta))>x^{1-a-O(\eta)}.
\]
The fixed gap between \(1-a\) and \(a-\eps_0\) guarantees crossing. Since
the last prime is below \(x^\lambda\), the resulting group has exponent in
\[
 [a-\eps_0-O(\eta),\,1-a+O(\eta)),
\]
and its complement satisfies the original bilinear range, including the
margins \(\gamma\leq1/2\) and \(\gamma\geq a-7\cdot10^{-6}\).

For the crossing columns of \eqref{eq:four-stopping-columns}, two
conditions require separate treatment.
\begin{itemize}
\item \textbf{Prime order.} A last prime \(r_0\leq L^B\) is fixed by value.
Larger \(r_0\) uses disjoint boxes of relative width \(L^{-D}\), replacing
cross-group comparisons by endpoint comparisons. Each error term contains a
second prime in the same fine box, including the case of two equal primes.
The Möbius signs and the prefix/last/suffix ownership do not change.
\item \textbf{Original stopping gates.} A condition \(d_i<B_i\), or the
corresponding first-crossing prefix comparison, can cross the final groups.
It is included in the simultaneous fine freezing. Take \(C=D+1\). If
\(B_i\leq L^C\), enumerate the possible integer prefixes and short products;
the gate becomes an exact constant. If \(B_i>L^C\), then \(B_i\eta>L\), and
any change of truth value lies in a multiplicative \(O(\eta)\)-neighbourhood
of \(B_i\). The fixed-scale thin-set estimate applies. The number of
low-threshold values over all coarse boxes is only
\(L^{O(1+D_0+C)}\).
\end{itemize}
After these operations, the integer coefficient of every box is fixed before
\(Q\) and the coherent class. With all other variables and the largest-prime
slot fixed, only logarithmically many interval conditions remain, and the
total variation is logarithmically bounded. Song--Yue's ordered-coefficient
SW lemma therefore applies \cite[Lemma 3.36]{SongYue176}.

\subsection{The short group in the surviving three-smooth branch}

In the surviving branch put
\[
 K=\kappa_1+\kappa_2+\kappa_3=\theta_F-m_0,
 \qquad m_0=\varpi+\delta_1+\delta_2+\delta_3.
\]
Thus \(m_0\) is the \(\log_x\)-exponent of the actual short integer
\(Pd_1d_2d_3\), including \(P\). At a witnessing point for each
retained short label, every pair of free axes has sum greater than
\(1-a-2\eps_0-2\log_x\theta\). Adding these inequalities gives
\begin{equation}\label{eq:short-low}
 m_0<\theta_F-\frac32(1-a)+3\eps_0+3\log_x\theta
 =\frac{3a-1}{2}+3\eps_0+o(1).
\end{equation}
For row 0 and rows \(1\leq\ell\leq5\), the schedule condition
\((3a-1)/2+.000008\leq u_\ell\) therefore gives \(m_0<u_\ell+10^{-6}\).

For rows \(6\leq\ell\leq14\), order the original colour exponents as
\(x_{(1)}\leq x_{(2)}\leq x_{(3)}\). The minimum-colour gate gives
\(x_{(1)}<\lambda+u_\ell\). Apply the uncrossed estimate to the middle
colour, anchored at the largest colour:
\[
 \delta_{(2)}<a-\varpi-x_{(3)}+\log_x4.
\]
Together with the pair bound for \(\kappa_{(1)}+\kappa_{(3)}\), this yields
\begin{align}
 m_0
 &=\theta_F-\kappa_{(2)}-(\kappa_{(1)}+\kappa_{(3)})\notag\\
 &<\theta_F-\kappa_{(2)}-(1-a)+2\eps_0+2\log_x\theta\notag\\
 &<2a-1+x_{(1)}+2\eps_0+\log_x(4\theta^2)\notag\\
 &=x_{(1)}-\lambda+2\eps_0+\log_x(4\theta^2)
 <u_\ell+2\eps_0+\log_x(4\theta^2).
\label{eq:short-high}
\end{align}
With \(\eps_0=10^{-8}\), sufficiently large \(D\), and sufficiently large
\(x\), the right side is again below \(u_\ell+10^{-6}\). Take \(M\)
to be the largest retained short integer in a nonempty smooth box and
\(N_i\) its three free-axis centres. The witnessing point for \(M\)
gives \(x/8\le MN_1N_2N_3\le16x\) since \(\theta\le2\). Each centre
has a fixed positive lower exponent and is at most \(x^{.43663}\). These are
exactly the three-smooth hypotheses of Section \ref{sec:trilinear}.

\subsection{One error account for both absolute centres}

Write the entire separated expression as
\begin{equation}\label{eq:unified-decomposition}
 Z(m)=\sum_{\ell\leq L^{C(D_0,D,B)}}f_\ell(m)+R_x(m),
\end{equation}
where each \(f_\ell\) is an admitted bilinear or three-smooth convolution
with the representative scalar, original signs and factorial multiplicities.
Here \(Z\) denotes the tricolour contribution restricted to the shifted
window, with zero extension. The boxes,
frozen thresholds, and groupings depend on the original variables and fixed
grid labels, but not on \(Q\) or the coherent class. The representation
number of each \(m\) is bounded by a fixed divisor power.

The following counting bound is used for every exceptional family. If the
marked integers have cardinality \(N\) and reciprocal sum \(H\), then the
unweighted cost, summed over the true progression and the unit centre, is
\begin{equation}\label{eq:marked-count}
 E_0=xL^{c_0}H+x^{.539+o(1)}N.
\end{equation}
Indeed, fixing a marked factor and \(Q\), the cofactor in a true progression
occupies at most one residue class. In the unit centre it contributes zero
unless the marked factor is coprime to \(Q\), in which case the coprime
interval count divided by \(\vphi(Q)\), for an interval of length \(Y\), is
\[
 \frac{Y}{Q}+O\Bigl(\frac{\tau(Q)}{\vphi(Q)}\Bigr).
\]
The stated \(Q\)-sums give \eqref{eq:marked-count}. The total expansion
weight is at most \(\tau(m)^rL^r\) for a fixed \(r\). A progression divisor
moment and Cauchy--Schwarz on the complete expansion, performed once for the
true progression and once for the unit centre, convert \(E_0\) into the
weighted cost
\begin{equation}\label{eq:weighted-cauchy}
 (xL^{C_r}E_0)^{1/2}.
\end{equation}
Use this bound on the union of the original hard boundaries before
summing over coarse indices. For the fine errors, apply it to all fine
boxes together within each retained coarse index. If \(F_s\) is the
unhit contribution for index \(s\) and \(G_s\) is its sum of smooth
convolutions, the exact accounting on \([1,3x]\) is
\[
 \ii_{I_i}F_s=G_s+\ii_{I_i}(F_s-G_s)-\ii_{[1,3x]\setminus I_i}G_s .
\]
The second term is supported at coarse boundaries and the last term
at the window edges. Indeed at any kept label all three coordinates
are within a factor \(\theta^2\) of a witnessing point. Hence all
products lie in \([1,3x]\) eventually. The partition weights sum to at
most 1 there. The extra logarithmic saving per coarse index is specified below.

The remainder has four sources.
\begin{enumerate}
\item \textbf{Synchronized product gates and coarse endpoints.} For a fixed
 threshold \(x^a\) or a coarse \(B_i\), use the low-threshold enumeration and
high-threshold thin-layer argument above. Since \(\log_xB_i\leq a+O(\eta_0)\),
the modulus endpoint exponent is at most \(.539+a+o(1)\). A coarse colour
condition \(d_iw_i\in C_i\) changes only within \(O(\eta)\) of a coarse
endpoint. Geometric summation over the endpoint heights gives the unweighted
bound
\begin{equation}\label{eq:coarse-error}
 xL^{O(1)+D_0-D}+x^{.539+a+o(1)}L^{D_0-D}.
\end{equation}
In tricolour rows \(a\leq.43662\), so \(.539+a\leq.97562<1\).
\item \textbf{Original hard gates, short windows, and scalar approximation.}
The small thresholds are
\[
 a,\quad \lambda,\quad \zeta,\quad d,\quad .089,\quad .2,
\]
together with \(.4\), all at most \(.44858\). Their fixed thin-set and endpoint estimates have
modulus exponent at most
\(.539+.44858<1\). The original short-window endpoints and piecewise
Lipschitz scalar readings use the same estimates, including both unit
centres and smooth tails outside the original short window.

The complementary large thresholds \(1-a\), ranging from \(.55142\) to \(.6\),
use a different count. Let \(M\) be a set of large integer divisors with
\(|d-Y|\leq\delta Y\), where \(Y\geq x^{.54}\) and \(0\leq\delta\leq1/2\).
For each fixed complementary integer \(e\), the congruence \(ed\equiv a\pmod q\)
has at most \(2\delta Y/q+1\) solutions in \(M\). Since \(e\leq6x/Y\), the
whole progression count is at most
\[
 \frac{6x}{Y}\left(\frac{2\delta Y}{q}+1\right).
\]
Combining the progression and unit centre gives at most
\(36x\Delta\,\tau(q)^7/q\) when \(\delta\le\Delta\) and \(q\leq \Delta Y\).
A finite union indexed by \(I\) of such gates
costs
\[
 8x(6|I|\Delta)\logCap(x)^{2^7}.
\]
Here \(\logCap(x)=1+\log x\). For the original faces take
\(\Delta=44/R_0\) with \(D_0\) sufficiently large.
Eventually \(q\le x^{.539}\le\Delta Y\), so the weighted progression
moment and Cauchy--Schwarz make this cost \(xL^{-A}\). The large divisor and
its short interval are counted directly; the invalid exponent
\(.539+(1-a)\) is never used.
\item \textbf{Last primes and a second prime in one fine box.} Small last
primes are enumerated; large ones use fine endpoint comparisons. The main
term is \(xL^{1-D}+xL^{-B}\) times fixed logarithmic powers, and the modulus
endpoint term is at most
\[
 x^{.539+2\lambda+o(1)}\leq x^{.939+o(1)},
\]
including equal primes.
\item \textbf{Repeated prime squares and SW-internal exceptions.} For a
non-squarefree restored term, there is \(p>x^{.089}\) with \(p^2\mid n\).
Split at \(p\leq x^{.3}\). In the small range, enumeration of \(p\) gives
the residue-class bound
\[
 3x^{.911}\logCap(x)/q+x^{.3}.
\]
In the large range, write \(n=rp^2\), with \(p\leq2x^{.5}\) and
\(r\leq3x^{.4}\). For each fixed \(r\) and squarefree \(q\), there are at
most \(\tau(q)\) square roots modulo \(q\), so the residue-class count is at
most
\[
 3x^{.4}\tau(q)(2x^{.5}/q+1).
\]
The two enumerations combine into
\[
 H_x(q)=9x^{.911}\logCap(x)\tau(q)/q+4x^{.4}\tau(q).
\]
With a coefficient bound \(D\), the two centres cost at most \(2DH_x(q)\).
Summing over the actual moduli gives
\begin{align}
 \sum_q\tau(q)^7H_x(q)
 &\leq9x^{.911}\logCap(x)\sum_q\tau(q)^8/q
   +4x^{.4}\sum_q\tau(q)^8\notag\\
 &\leq x^{.911+o(1)}+x^{.4+.539+o(1)}
 =x^{.911+o(1)}+x^{.939+o(1)}.
\label{eq:repeat-modulus-cost}
\end{align}
Taking \(D=Cx^{.01}\) gives a total fixed-power cost below \(x^{.95+o(1)}\),
which is absorbed into \(xL^{-A}\). Small prime squares and wholly
excessively smooth groups inside the SW argument are handled separately in
the proof of Lemma 3.36 \cite{SongYue176}; Lemma B.7 is not applied
indiscriminately to every repeated factor.
\end{enumerate}

Take \(A=39\). First choose \(D_0\) large enough for the original
hard boundaries and the \(O(1/R_0)\) scalar errors to cost \(O(xL^{-A})\).
There are at most \(12L^{C_0}\) retained coarse indices with
\(C_0=15(D_0+4)\): up to eleven ordered bins, a product bin and
three colour bins, each with \(O(R_0L)\) possibilities. For each index
require \(O(xL^{-A-C_0})\) for the fine errors and the two window
edges together. Choose \(B\), then \(D\), sufficiently large for this
after \eqref{eq:weighted-cauchy}. This order pays the sum over the
coarse indices without multiplying the original hard-boundary cost
by their number. The repeated-square count already bounds a weighted
sum and needs no second Cauchy step. The fixed powers \(.97562<1\) and \(.939<1\), the
large-gate logarithmic saving, and the repeated-square bound below
\(x^{.95+o(1)}\) supply the required savings.

For each remaining convolution box, apply the appropriate estimate of
Sections \ref{sec:moduli}--\ref{sec:trilinear}. Dense divisor selection
inside those estimates occurs after the integer box has been fixed and does
not alter its weight. Request enough logarithmic saving to pay for all boxes
and smooth seminorms:
\begin{equation}\label{eq:box-saving}
 \sup_{\mathbf b\in\mathfrak C_i}\sum_{Q\in\mathcal Q}\tau(Q)^7
 |\Delta_{f_\ell}(Q,b_Q)|
 \ll_A xL^{-A-C(D_0,D,B)-C'D-1},
\end{equation}
uniformly in \(\ell\). For the remainder, the two absolute centres satisfy
\[
 |\Delta_R(Q,b_Q)|
 \leq\sum_{m\equiv b_Q\;(Q)}|R(m)|
 +\frac1{\vphi(Q)}\sum_{(m,Q)=1}|R(m)|.
\]
Summing first over moduli and then over boxes, with the finite triangle
inequality in that order, gives
\begin{equation}\label{eq:remainder-two-centres}
 \sup_{\mathbf b\in\mathfrak C_i}\sum_{Q\in\mathcal Q}\tau(Q)^7
 \left(\sum_{m\equiv b_Q\;(Q)}|R_x(m)|
 +\frac1{\vphi(Q)}\sum_{(m,Q)=1}|R_x(m)|\right)
 \ll_A xL^{-A}.
\end{equation}
The absolute-centre estimate is completed before the centred convolution
terms are recombined. Section \ref{sec:recovery} now restores the original
colour-wise discrepancy.

\section{Recovery of the original coherent discrepancy}\label{sec:recovery}

The decomposition in Section \ref{sec:convolution} is linear and pointwise.
The finite first-crossing identities preserve every signed
Möbius prefix, last prime, suffix, and original colour label. Section
\ref{sec:separation} estimates the main convolution boxes and the remainder
in the same two centres. Combining them gives, for each legal original test
\(T\),
\begin{equation}\label{eq:uniform-colour-estimate}
 \sup_{\mathbf c\in\mathfrak C_i}\sum_{Q\in\mathcal Q_T}\tau(Q)^7
 |\Delta_{Z_T\ii_{I_i}}(Q,c_Q)|\ll xL^{-39}.
\end{equation}
The supremum is over the fixed colouring family \(\mathfrak C_i\), with all
projections of one colouring taken together. The modulus family is the
actual support family described in Section \ref{sec:moduli}, and the
estimate is uniform over the finitely many tests and rectangles.

For the inner and last labels and single row 0, the middle-region part uses two groups of
mass at least \(.4\). Outside it, the large-prime cancellation and
\eqref{eq:inner-decomposition} reduce to the small, one-large-prime, and
three-colour columns. For the positive-index single labels, the small, marked, and
tricolour columns are expanded before the middle region is subtracted, so
every application of a convolution theorem concerns the complete original
sum rather than a prematurely restricted support.

The coefficient boxes have fixed divisor-power multiplicity. All scalar
readings are bounded and piecewise Lipschitz on their labels, including the
auxiliary kernels whose genuine denominator is at least \(.004\). The small
hard endpoints are at most \(.44858\). For \(1-a\geq.55142\) the
complementary-cofactor count of Section \ref{sec:separation} applies,
while the last-prime comparison has
endpoint exponent at most \(.539+2\lambda\leq.939\). Thus the same error
account covers inner, last, and single without an additional modulus-dependent
box choice.

It remains to reverse the colouring identity. Let \(\mathcal S_{jk}\) be the
support of possible \(S\) on a given rectangle. Enlarge each fibre only after
restricting to this support. By \eqref{eq:coloured-error} and
\eqref{eq:uniform-colour-estimate}, the normalized analytic error is bounded
by a fixed multiple of
\[
 r^{74}R^{36}\vphi(W)L^{1-39}.
\]
Here \(r=M/B_R\) has a finite limit, \(R=B_R\ll L\), and \(W\leq L\)
eventually. Thus the expression is \(O(L^{-1})\). The factor
\(108^{|S|}\) has already been absorbed into \(\tau(Q)^7\), and the finite
set of rectangles contributes only a constant.

This proves the three fields of the distribution structure used by the
sieve:
\begin{itemize}
\item every inner discrepancy with \(j,k\leq26248\) and \(j\ne k\) or
\(a=d\) tends to zero;
\item every last discrepancy with distinct inner layers tends to zero;
\item every single discrepancy satisfying
\(10(j+k)\leq10^6H_a\) tends to zero.
\end{itemize}
All use the same wheel root, the same shifted interval \(I_i(x)\), and the
true unit centre. The diagonal inner prime test consequently recovers the
physical erased integral on the diagonal and zero off it. The last and
single off-diagonal limits vanish. These conclusions supply the distribution
inputs to the positive-quadratic comparison.

\section{Main-term recovery and the rough spectrum}\label{sec:mainterm}

\subsection{Harmonic denominator and erased forms}

The harmonic fragment limit is taken after fixing the finite grid. For the
ordinary denominator, the 37-axis product is squarefree. For an erased pair,
only each restored 37-axis product is required to be squarefree; the two
restored integers may share factors. Inserting the two erased coordinates
and applying Fubini gives the 36-axis squared form. The normalizers are
\(\rho_*^{-37}\) for the denominator and \(\rho_*^{-38}\) for every erased
square, exactly as in Section \ref{sec:sieve}.

Write \(I^\sharp=\int (F^\flat)^2\,d\lambda_c^{37}\). For \(d\in\{0,1\}\)
let \(J^\sharp_{i,j,d}\) integrate \(e_i(Y)^2\) against \(\lambda_c^{36}\)
on layer \(j=\lceil 10^5\sum_{a\ne i}Y_a(\R)\rceil\), with the additional
restriction \(E_i(Y)^c\) when \(d=1\). Removing one coordinate only shrinks
an upper gate. A lower gate is tested on the retained side. The squarefree
mother support also makes the
sets of primes at distinct retained positions disjoint. These finite facts
identify the arithmetic upper and lower events with their physical integral
counterparts.

The ordinary interval means and the independent diagonal differ by a
74-state CRT tensor estimate. The total divisor-product exponents remain
below the ordinary progression envelope: the wide band contributes less than
\(.2916+.208\), and the terminal contribution is at most
\(.26248+.237\). After division by \(D_{\rm scale}\), the ordinary
denominator limit is \(\rho_*^{-37}I^\sharp\). After division by
\(P_{\rm scale}\), an ordinary same-layer erased pairing has limit
\(\rho_*^{-38}J^\sharp_{i,j,c\vee d}/\max(a,b)\), and a different-layer
pairing has limit zero. Here \(a,b\) are the auxiliary radii and \(c,d\)
the two lower-gate flags. Indeed, writing \(G(W,R)=\sum_{l\le R}'1/\vphi(l)\)
with the restrictions of Section \ref{sec:labels}, the auxiliary diagonal
contributes \(B_xG(W,\min(R_a,R_b))/(G(W,R_a)G(W,R_b))\), which tends
to \(1/\max(a,b)\).

To justify the Selberg transfer, expand \(S_r(m)\) on the strictly
\(.089\)-rough support. For \(D\) a subset of its prime factors and
\(d=\prod_{p\in D}p\), the summand with sign \((-1)^{|D|}\) has size
\[
 \frac{d}{\vphi(d)}\,\frac{G(Wd,\lfloor R_r/d\rfloor)}{G(W,R_r)}
 =(1-t_x(D)/r)_++o(1).
\]
The harmonic limit \(G(W,\lfloor x^u\rfloor)/B_x\to u\) is uniform on
\([0,r]\) by monotonicity and a finite mesh. For \(d\le R_r\) use
\(u=r-t_x(D)\), and for \(d>R_r\) the summand vanishes. The extra primes
excluded from \(G\) cost at most \(\sum_{p\mid d}1/(p-1)=o(1)\) after
division by \(G(W,R_r)\), and \(d/\vphi(d)=1+o(1)\). There are at most
\(2^{11}\) terms, so both kernel coordinates converge uniformly to their
profile readings by continuity on a bounded set with denominator at least
\(.004\). The labels are bounded and vanish off this rough support. On it
\(S_{.089}=1\), so the absolute mixed error after summation and normalization
is bounded by \(o(1)\) times the sum of the two bounded ordinary
\(.089\)-arm diagonal forms, using \(2|uv|\le u^2+v^2\).
This is the transfer in \texttt{GateAuditCenter.gram\_difference} \repo.

\subsection{The true unit centre and ordered primes}

At a hit modulus, the centre is the genuine
\(\vphi(Q)^{-1}\ii_{(m,Q)=1}\) on \(m=n+h_i\). The wheel sieve first fixes
a class coprime to \(W\), and the rough label restricts \(m\) to squarefree,
strictly \(.089\)-rough integers with at most 11 prime factors. All available
non-wheel primes exceed 168. A prime hitting two different retained
positions therefore gives an empty intersection.

The true local matrix is distinct from its diagonal approximation. Let
\(a,b\) range over the 37 states, empty or one of 36 retained owners, and
write \(|a|\) for the number of retained owners in \(a\). Put
\(\operatorname{free}_p(a)=(p-1)^{-|a|}\) and
\[
 D_p(a,b)=\ii_{a=b}(p-1)^{-|a|},\qquad
 \sum_{a,b}D_p(a,b)=1+\frac{36}{p-1}.
\]
The actual local kernel is
\[
 K_p(m;a,b)=
 \begin{cases}
 \operatorname{free}_p(a)\operatorname{free}_p(b),&p\mid m,\\
 \operatorname{unitKernel}_p(\operatorname{pos}a,\operatorname{pos}b),
 &p\nmid m,
 \end{cases}
\]
where the second entry averages the two local factors over uniform
\(m'\in(\Z/p\Z)^\times\), with \(n=m'-h_i\) and empty factors equal to 1.
The two
matrix products are
\[
 \prod_pK_p(m;a_p,b_p)\quad\text{and}\quad\prod_pD_p(a_p,b_p).
\]
The second is the independent diagonal model; no diagonal identity is
imposed on the true kernel.

The local approximation bounds are
\[
 |K_p-D_p|\leq\begin{cases}2/p,&p\mid m,\\8/p^2,&p\nmid m.\end{cases}
\]
Consequently the total local error at \(m\) is at most
\[
 128\cdot37^2/p^2+2\cdot37^2\ii_{p\mid m}/p.
\]
Set
\[
 \sigma_x=128\cdot37^2\sum_{p\in P}p^{-2}
 +11\cdot2\cdot37^2x^{-.089}.
\]
The auxiliary tensor perturbation inequality gives
\begin{equation}\label{eq:tensor-envelope}
 \sum_{\mathbf a,\mathbf b}
 \left|\prod_pK_p(m;a_p,b_p)-\prod_pD_p(a_p,b_p)\right|
 \leq M^{36}(e^{\sigma_x}-1),
\end{equation}
with \(M=\prod_{p\in P}(1+1/(p-1))\). The limit is taken after normalization.
Each erased coefficient is bounded by \(C_0M/B_R\) by summing the
inserted \(1/\vphi(d_i)\) weights. Restoring the two arrays and applying
\eqref{eq:tensor-envelope} bounds the normalized centred error at each
\(m\) by
\[
 B_R^{-36}(C_0 M/B_R)^2 M^{36}(e^{\sigma_x}-1)
 = C_0^2(M/B_R)^{38}(e^{\sigma_x}-1)=o(1).
\]
Here \(M/B_R\) is bounded and \(\sigma_x\to0\) as the wheel grows.
The strictly rough window has \(O(x/L)\) members by the elementary upper
sieve, so the error remains \(o(1)\) with the scalar factor \(L/x\).
The remaining analytic term is the coherent distribution error of
Section \ref{sec:recovery}.
The normalization satisfies
\[
 \frac{B_R^{-36}}{\vphi(W)P_{\rm scale}}=\frac{L}{x}.
\]

Ordered prime factors are evaluated separately from this distribution
input. The prime number theorem gives the last-prime atom and the density of
a fixed ordered prefix. For prefix product \(1\le P\leq x^{1-\delta}\),
fixed \(\delta>0\), and \(1\leq u\leq v\leq2\), uniformly
\[
 \frac Lx\#\{p\text{ prime}:ux/P\le p\le vx/P\}
 =\frac{v-u}{P(1-\log_xP)}+O_\delta(1/(PL)).
\]
The prefix weights \(1/P\) have bounded total mass by the reciprocal-prime
estimate on the fixed bands, so the summed error tends to zero. The
band reciprocal-prime sums and finite product measures then give a weak
limit for bounded measurable tests that are almost everywhere continuous.
Repeated primes, classification boundaries, and support boundaries have
measure zero.

\subsection{The diagonal rough-spectrum integrals}

For \(N\geq2\), let \(\Delta_N\) be the simplex
\(z_i\geq.089\), \(\sum_{i=1}^Nz_i=1\), with the first \(N-1\) coordinates
as integration variables. Define
\[
 V_{.208}(z)=\sum_{D\subseteq\{1,\ldots,N\}}(-1)^{|D|}
 \Bigl(1-\sum_{i\in D}z_i/.208\Bigr)_+ .
\]
Let \(A_\ell(z)\) be the original label from Section \ref{sec:labels},
extended by zero outside its support. The composite diagonal cost is
\begin{equation}\label{eq:spectrum-cost}
 R_{\ell,N}=\frac1{N!}\int_{\Delta_N}
 \frac{A_\ell(z)^2}{(\prod_i z_i)(.004+.996V_{.208}(z)^2)}
 \,dz_1\cdots dz_{N-1}.
\end{equation}
The prime atom contributes 1. The scalar requirement for
\(1\leq\ell\leq17\) is
\begin{equation}\label{eq:scalar-requirement}
 (1-B_\ell)\left(1+\sum_{N=2}^{11}R_{\ell,N}\right)\leq1,
\end{equation}
which is equivalent to the original \texttt{ScalarBounds} inequality
\((1-B_\ell)^2z_\ell\leq1-B_\ell\). Every nonzero label has
\(\lambda_\ell>.1\), so the denominator is positive and the integrand is
bounded on its support.

The formal \texttt{value} function indexes \eqref{eq:spectrum-cost} as
\(R_{\ell,N}=\texttt{value}(N-1)(\texttt{inner}\ \ell\ \ell)\).
The price table uses cells \((\ell,j)\) with \(0\leq j\leq9\), corresponding
to \(N=j+2\). If \(C_{\ell,j}\) is the integer rate in units of \(10^{-14}\),
the itemized certificate is
\begin{equation}\label{eq:item-price}
 R_{\ell,j+2}\leq C_{\ell,j}/10^{14}.
\end{equation}
Summing over \(j\) and checking
\begin{equation}\label{eq:integer-price}
 (10^8-10^8B_\ell)\Bigl(10^{14}+\sum_{j=0}^9C_{\ell,j}\Bigr)
 \leq10^{22}
\end{equation}
proves \eqref{eq:scalar-requirement}. The smallest slack in these 17 integer
comparisons is \(665313783058\), at row 11.

The low five rows reduce to three parent simplices and depth-eight midpoint
trees. In the four-prime simplex, with \(\delta=5a-2\), the affine height is
\[
 \alpha+\frac{\beta}{\delta}(1-z_{\max}-3/5).
\]
In the five-prime simplex it is the constant \(10\alpha-24\). Their
combinatorial multipliers include respectively \(4/4!=1/6\) and the
negative-vertex Jacobian ratio \(1/3\).

For the high rows with \(N\ge3\), a singleton of mass \(>1-a\) leaves at
least two other entries of total mass \(<a\). All subsets of those entries
are small, and the constant and singleton terms of the inversion sum cancel.
No mark or tricolour term can use the large entry, so the label vanishes.
For the remaining configurations, sorting \(z_1\le\cdots\le z_N\) cancels
the factor \(1/N!\) by symmetry. The chamber decomposition fixes the small-set
table, removable marks, and tricolour gates. On each chamber the height is
affine. The 16 maximal-small-set types cover \(N=3,\ldots,9\), and ten or
more primes are excluded by \(N\lambda_\ell>1\). The explicit zero branches
also include \((\ell,N)=(6,6),(7,6),(8,6),(9,6),(10,6),(15,8)\).

On a parent simplex, set
\[
 v(z)=1-\sum_i(1-z_i/.208)_+,\qquad q(v)=.004+.996v^2.
\]
Since \(3\lambda_\ell>.208\), \(V_{.208}\geq v\). The function \(v\) is
concave. It is affine only on a chamber where the set of positive parts is
fixed; across a fold we use concavity without asserting an affine formula.

Write \(w(z)=(\prod_jz_j\,q(v(z)))^{-1}\). On a parent simplex let its
vertices be \(z^{(i)}\), with vertex lower bounds \(v_i\). If all \(v_i>0\)
and \(249\min v_i^2\geq1\), then
\[
 v(z)\geq\sum_i\lambda_iv_i>0,\qquad z=\sum_i\lambda_iz^{(i)}.
\]
On this range \(\log q(v)\) is concave, so \(-\log q(v)\) is convex
and non-increasing. Its composition with the concave \(v(z)\) is convex.
Since \(-\sum_j\log z_j\) is also convex, \(w\) is log-convex and hence
convex. Therefore
\begin{equation}\label{eq:vertex-interpolation}
 w\Bigl(\sum_i\lambda_iz^{(i)}\Bigr)
 \leq\sum_i\lambda_i w(z^{(i)}).
\end{equation}
The condition \(249v^2\geq1\) is exactly \(.996v^2\geq.004\), which gives
the stated concavity of \(\log q\). If the vertex condition fails, we use
the universal lower denominator \(.004\). The affine height is squared only
after this one-sided density bound. Cubic barycentric moments then evaluate
each leaf price. Overlapping covers can only increase an upper bound because
the integrand is nonnegative.

The other 110 item prices are kernel-verified. The 60 high cells listed in
Appendix \ref{app:cells} are grouped as \(\HighIntegrals\) in the formal
interface. Their independent rational
certificate uses the same vertices, signed determinants, parent prices, and
geometric coverage.

\section{The positive-quadratic transfer}\label{sec:positivity}

\subsection{One auxiliary axis for all heights}

Fix a detection position \(a\). Inner layers are indexed by
\(0\leq i\leq26248\), with upper endpoint \(10^{-5}i\), and outer layers
by \(26249\leq j\leq29140\). Two adjacent outer layers share the integer
price \(w_p\), where
\[
 p=\lfloor(j-26249)/2\rfloor,\qquad D_0=2^{28}.
\]
The frozen \(w_p\) are positive and non-increasing for \(0\le p<1446\),
and \(w_p=0\) for \(p\geq1446\). Define
\[
 n_\ell(i)=w_{\lfloor(10^6H_\ell-10i-262480)_+/20\rfloor},
 \qquad
 k(i,t)=\#\{0\leq\ell<18:t<n_\ell(i)\},\quad0\leq t<w_0.
\]
The outer coefficients are \(a_{jt}=D_0\ii_{t<w_p}/w_p\).
Whenever \(a_{jt}\ne0\) and \(k<18\), the pairing condition
\[
 10i+10j\leq10^6H_k
\]
holds. Indeed the \(n_\ell(i)\) are non-increasing in \(\ell\), so
\(n_k(i)\le t<w_p\) forces the index defining \(n_k(i)\) to exceed \(p\).
Thus \(10^6H_k-10i\ge262480+20(p+1)\ge10j\).
For \(k=18\), the ordinary terminal pairing is available. If
\(B_0=0,B_{18}=.763\), and
\[
 \Psi_i=\frac1{D_0}\sum_{0\leq t<w_0}B_{k(i,t)}
 =\frac1{D_0}\sum_{\ell<18}n_\ell(i)(B_{\ell+1}-B_\ell),
\]
then
\[
 D_0^{-1}\sum_ta_{jt}=1,\qquad
 D_0^{-1}\sum_ta_{jt}^2=D_0/w_p.
\]
These are finite identities; the auxiliary sum is a finite weight, not a
probability assumption.

\subsection{Subtracting a nonnegative square}

Write \(\mathcal B_j(n)\) for the contribution of passing layer \(j\)
to the erased sum of Section \ref{sec:sieve}, including \(B_R^{-36}\),
and \(J_j=\rho_*^{-38}J^\sharp_{a,j,1}\). At \(m=n+h_a\) set
\(P=\Pi(m)v\), \(U_k=U(A_k)\) for \(k<18\), and
\(U_{18}=\operatorname{terminal}\), so \(U_0=P\).
Put \(r_i=(1+\Psi_i)^{-1}\), \(k=k(i,t)\), and
\(E_{it}=P-(1-B_k)U_k\). On all original integers in the short window,
\[
 0\leq\left\|\sum_i r_iE_{it}\mathcal B_i+
 \sum_j a_{jt}V\mathcal B_j\right\|^2 .
\]
Here inner products sum over the wheel class in the short window and
are divided by \(P_{\rm scale}\).

For distinct inner layers, the mixed products tend to zero by Sections
\ref{sec:recovery} and \ref{sec:mainterm}, using the ordinary diagonal
when both tests are terminal. Different outer layers also use that diagonal.
Within one inner layer, one \(t\) uses one \(k\), and \(U_k=P\) on primes.
Put \(z_0=1\), \(z_k=1+\sum_{N=2}^{11}R_{k,N}\) for \(1\le k\le17\),
and \(z_{18}=1/.237\). By \eqref{eq:scalar-requirement} and
\(1-B_{18}=.237\),
\[
 \lim\|E_{it}\mathcal B_i\|^2
 = J_i\bigl(1-2(1-B_k)+(1-B_k)^2z_k\bigr)\le J_iB_k.
\]
In a mixed inner--outer term with \(a_{jt}\ne0\), the pairing of
\(U_k\mathcal B_i\) with \(V\mathcal B_j\) tends to zero by the single
estimate for \(k<18\) and by the ordinary mixed diagonal for \(k=18\).
The \(P\)-term remains, with \(P\cdot V=\Pi(m)\). With
\(C_*=.996/.208+.004/.089\), averaging over \(t\) gives
\[
 2\left\langle\sum_i r_iP\mathcal B_i,\sum_jV\mathcal B_j\right\rangle
 \geq-\sum_i r_i^2\Psi_iJ_i-
 \sum_j C_*D_0J_j/w_p+o(1).
\]
The genuine core has inner part
\(\sum_i(2r_i-r_i^2)J_i+o(1)\). Adding the two expressions and using
\[
 2r_i-r_i^2-\Psi_i r_i^2=r_i
\]
produces the signed physical price lower bound. Every \(J\) retains the
common \(\rho_*^{-38}\) normalization and the actual gates.

For the limiting step, one can equivalently subtract the square on the
integers before taking limits. With all layers now labelled
\(0,\ldots,29140\), set \(r_i=0\) on outer layers and define \(v_{it}\) as
\(r_iE_{it}\) on inner layers and \(a_{it}V\) on outer layers. The finite
symmetric kernel
\begin{align}
 Q_{ij}(m)=\Pi(m)(r_i+r_j-r_ir_j)
 -D_0^{-1}\sum_{t<w_0}v_{it}(m)\cdot v_{jt}(m)
\label{eq:finite-q}
\end{align}
has no unsupported prime/outer pairing. On inner--outer pairs,
\[
 Q_{ij}=D_0^{-1}\sum_t r_i(1-B_{k(i,t)})a_{jt}U_{k(i,t)}\cdot V.
\]
Thus every required limit is either a rough diagonal, a genuine prime inner
diagonal, an ordinary terminal diagonal, or a legal coherent pairing.

\subsection{The final comparison with restoration costs}

Restore the detection index \(i\) and write \(J_{ij}=\rho_*^{-38}J^\sharp_{i,j,1}\)
and \(F=J_{\rm fail}/\mathcal D\). Let \(T_i=\sum_{j\le26248}r_j\mathcal B_j\),
\(Y_i=\sum_j\mathcal B_j\), and let \(\mathcal F_i\) be the failed part
of the erased sum at position \(i\). On detected primes
\(A=Y_i+\mathcal F_i\), so
\[
 A^2\ge 2T_iY_i-T_i^2+2T_i\mathcal F_i.
\]
Multiply this inequality by \(\Pi(m)\) and subtract the auxiliary square
on the right over the entire wheel window, with weight \(D_0^{-1}\)
for each \(t\). This gives the kernel \eqref{eq:finite-q} for the first
two terms after subtraction.
For the last term apply Cauchy jointly over positions and detected primes.
Since \(\|V(m)\|_{\R^2}^2=1\) there, the sum of \(\mathcal F_i^2\) is bounded by
the sum of \(\|V(m)\|_{\R^2}^2\mathcal F_i^2\) over the entire wheel window.
The ordinary diagonal gives the normalized limit
\(C_*\rho_*^{-38}J_{\rm fail}=\mathscr L C_* F\) for this enlargement.
Put
\[
 U=\sum_i\sum_{j\leq26248}r_j^2J_{ij},\qquad
 G=\lim\frac{\sum_{i,n}\sum_{j,k}Q_{jk}(n+h_i)\mathcal B_j(n)\mathcal B_k(n)}
                 {P_{\rm scale}}.
\]
Here each layer is evaluated at the indicated position \(i\).
The normalized detected sum of \(T_i^2\) tends to \(U\). Thus the lower
limit of the difference in \eqref{eq:two-primes}, divided by
\(P_{\rm scale}\), is at least
\begin{equation}\label{eq:final-comparison}
 G-2\sqrt{U\mathscr L C_*F}-\mathscr L I^\sharp/\mathcal D,
 \qquad \mathscr L=\mathcal D/\rho_*^{38}.
\end{equation}
Since \(0<r_j\le1\) on inner layers, Cauchy on the inserted axis gives
\[
 0\leq U\leq\mathscr L\,37(.2916)(1.000000000042).
\]
Write \(\pi_j=r_j\) on inner layers and \(\pi_j=-C_*D_0/w_p\) on outer
layers. Let \(\text{signedBase}\) be the sum over positions of the
integrals of the squared physical erasure of the mother \eqref{eq:mother}
before any gates,
weighted by \(\pi_j\) at the retained layer and divided by \(\mathcal D\).
The upper and lower gate certificates give
\[
 G/\mathscr L\geq\text{signedBase}-\text{upperCuts}-F.
\]
Since \(\pi_j\le1\), removing failed configurations from the upper-gated
form loses at most \(F\). The ordinary
Cauchy cross-term is charged once in the square root.

Section \ref{sec:certificate} proves
\[
 \text{finiteBase}\geq1.001043559689,\qquad
 I^\sharp/\mathcal D\leq1.000000000042,
\]
\[
 \text{upperCuts}\leq.000390029886,\qquad
 F\leq15667425\cdot10^{-18}.
\]
Substitution into \eqref{eq:final-comparison}, including the cross-term,
gives the normalized lower bound
\begin{equation}\label{eq:positive-margin}
 \mathscr L\left(
 1.001043559689-1.000000000042-.000390029886-.000057167627
 \right)
 =\mathscr L(0.000596362134).
\end{equation}
This is strictly positive. Consequently \eqref{eq:two-primes} holds for
every sufficiently large \(x\) in the construction. Summing over the base
integer \(n\) gives two distinct detection positions with prime entries in
one translate of \(\mathcal H\). The successor-prime conversion therefore
completes the written deduction of Theorem \ref{thm:main} from its stated
analytic and integral inputs.

\section{The rational certificate and the final margin}\label{sec:certificate}

\subsection{One frozen coefficient vector}

The fixed witness uses 12798 profile integers, 12798 weights, 1446 ordered
prices, 18 section values, and 19 error values. Its SHA-256 digest is
\begin{center}
\texttt{238994f35bae9c1eafb4a3d1ec041b7515af8ead32f2bc5c60ec559a17cdeb87}.
\end{center}
The complete data and its independent readers are available in the project
source \repo. The profile and weight integers share \(C=2^{42}\). The
one-axis mass rounding base is \(B=2^{108}\), \(R=C^2B\), prices are scaled
by \(2^{28}\), and signed downward rounding uses \(Z=2^{96}\).

The same marked-position conventions apply to the physical and integer
calculations. There are 37 equal-position choices and \(37\cdot36\)
distinct-position choices. If the erased axis is marked, its contribution is
averaged over the other 36 positions. After restoring the two inserted axes,
the exact integer denominators are
\[
 C^2R^{37},\qquad 5000\cdot36R^{38}Z\,40^{36}.
\]
The full signed contraction is performed before downward rounding. The
common two-erasure and 36-axis error coefficient is bounded by
\(152\cdot2^{-106}\). In \texttt{RoughCost.transfer\_N} \repo{} the
absolute loss after summation is at most
\[
 h\,2^{31}\,(152\cdot2^{-106})\,1422\cdot37(1.000000000042),
\]
using the absolute price bound \(2^{31}\) and the denominator bound below.
The upper gates can only decrease the denominator, hence
\[
 I^\sharp/\mathcal D\le D^+\leq1.000000000042.
\]
The numerator receives a downward correction of at most
\(42337501915\cdot10^{-30}\), giving
\[
 N^-\geq1.001043559689.
\]
That correction is assigned only to the numerator.
The 40-subcell lower sums are used before the deletion gates. Coordinatewise
decreasing densities and decreasing layer prices permit the Chebyshev lower
bound, including negative prices. In particular the resulting
\(\text{finiteBase}\) satisfies
\(N^-\le\text{finiteBase}\le\text{signedBase}\).

\subsection{The four upper gates}

For each upper gate \(r\), let \(I_r,J_r,K_r\) denote the table upper
bounds for the following integrals, each divided by \(\mathcal D\).
Use the ungated mother and its erasure \(e_i^0\). For \(I_r\) integrate
the mother square over failure of \(r\) on 37 axes. For \(J_r\) sum
\((e_i^0)^2\) over \(i\), integrating over failure of \(r\) on the
retained 36 axes. For \(K_r\) integrate
\(\max(1,(-\pi_j)_+^2)(e_i^0)^2\) over 37 axes on the mother grid
with gate \(r\) failing and positive marked mass at the inserted position
\(i\), then sum over \(i\). Here \(j\) is the retained layer and
\(\pi_j\) its signed price.

If the retained axes already fail an upper gate, the lost signed
contribution is bounded by the corresponding \(J_r\) since \(\pi_j\le1\).
Otherwise split \(e_i^0-e_i=\sum_r\delta_r\) by the first failed gate
of the insertion. At most \(m_r=\lfloor1421/d_r\rfloor\) positions
can carry a positive mark, so Cauchy bounds the linear term for \(r\)
by \(2\sqrt{m_r I_r K_r}\). For retained grid sum \(y\) the available
insertion mass is at most \(h(1422-y-d_r)_+\) and \(j\le20(y+36)\).
Put
\[
 \Gamma_r=\max_{0\le y\le1421}
       (-\pi_{20(y+36)})_+\,h(1422-y-d_r)_+ .
\]
Only negative prices require an upper bound on
\(-\pi_j(\sum_r\delta_r)^2\). They imply \(y\ge1277\), so
\(\delta_0=\delta_1=0\). Using \((\delta_2+\delta_3)^2\le
2(\delta_2^2+\delta_3^2)\) and Cauchy on each insertion gives the
last term below. The actual
polynomials are reconstructed by 109 pairwise coprime moduli, with an
independent 110th modulus checking each row. The signed deletion cost,
including first failure and negative-price effects, is
\begin{align}
 \sum_{r=0}^3\left(J_r+2\sqrt{m_rI_rK_r}+2m_r\Gamma_rI_r\right)
 &\leq(192083096+86620656+36876360+74449774)10^{-12}\notag\\
 &=.000390029886.
\label{eq:upper-cost}
\end{align}
The first-failure decomposition prevents overlapping regions from being
credited more than once. The positive inserted-mark condition is retained
in \(K\). These twelve raw/readout equalities and the two integer numerator
and denominator comparisons are discharged in the final assembly.

\subsection{The 45 lower gates}

For \(B=b_0,b_1,b_2\) define
\begin{align*}
 u_B(j)&=\int_{jh}^{(j+1)h}\max(e^{-14t/B},1/14)\,dt,\\
 \mathfrak D(B)&=\frac1{37}\sum_{|\mathbf j|\le1421}F(\mathbf j)^2
 \prod_a\left(\frac{u_B(j_a)}h+\frac1{500}\right).
\end{align*}
For a gate with \(b=b_l\le B\), failure is majorized by
\(e^{25.2}\prod_{a\ne i}\exp(-14X_a((0,b])/b)\).
The one-axis cell integral including this exponential penalty is at most
\(u_B(j)\). Indeed, split the Poisson process at \(b\). Under
\(\lambda_c\) the small mass has density \(\rho(t/b)\) after including
the zero-large-fragment factor. The remaining large-mass measure is
\(\delta_0+f(s)\,ds\), with \(f=0\) on \([0,b]\).
Expanding the Poisson series and marking one point gives
\[
 s f(s)=\ii_{b<s\le c}+\int_b^{\min(s,c)}f(s-u)\,du
 \quad(s>b).
\]
Induction in steps of \(b\) gives \(f(s)\le1/b\). Hence the penalized
total density at \(t\) is at most
\(e^{-14t/b}+b^{-1}\int_0^{(t-b)_+} e^{-14r/b}\,dr\),
bounded by \(\max(e^{-14t/B},1/14)\).
The inserted axis costs at most \(h\) without a penalty. Keeping just
the single \(1/500\) choices in the product bounds the sum over those
insertions after multiplication by 500. Thus \eqref{eq:failed-erased-form}
and Cauchy give
\[
 F=\frac{J_{\rm fail}}{\mathcal D}\le
 .2844\cdot500e^{25.2}\bigl(\mathfrak D(b_0)+\mathfrak D(b_1)+43\mathfrak D(b_2)\bigr).
\]
The third group contains gate indices 2 through 44. The integer comparison
enlarges \(.2844\) to \(S=.2916\) and \(e^{25.2}\) to \(87946982652\).
The three upper caps including these factors and 500, in units of
\(10^{-24}\), are
\[
 14166613770086,\qquad550074124623,\qquad22110132198.
\]
Their itemized sum with multiplicities \(1,1,43\) is
\[
 14166613770086+550074124623+43(22110132198)
 =15667423579223.
\]
Combining the three underlying integer contractions before rounding
upward gives
\[
 15667423579202.
\]
These are two different upward bounds for the same calculation; neither is
replaced by the other. Both are below \(15667425000000\). The certificate
uses
\[
 F\leq\mathrm{tinyMass}=15667425\cdot10^{-18}.
\]
Under the denominator bound, the failed signed-layer price together with
its ordinary Cauchy cross-term is at most
\begin{equation}\label{eq:lower-total}
 \mathrm{tinyMass}
 +2\sqrt{37(.2916)(1.000000000042)
 (.996/.208+.004/.089)\,\mathrm{tinyMass}}
 \leq.000057167627.
\end{equation}

\subsection{The high integral certificate}

The retained 60 cells comprise 54 nonzero-price cells and six explicit zero
prices. The independent certificate contains 344 retained chambers, 1166
parent simplices for \(N=3,\ldots,9\), 13238 leaves, and 1993 rejected
branches. Signed determinant identities verify the barycentric coordinates;
paired internal faces verify the chamber cover; integer vertex arithmetic
recomputes every parent price. Table \ref{tab:highcells} lists each cell and
its rate in units of \(10^{-14}\).

The remaining 110 cells are supplied by kernel results: the low five rows,
the two-prime column, the ten-and-eleven-prime exclusions, and the explicit
missing branches. The 60 high cells are grouped as \(\HighIntegrals\) in the
formal assembly, and the itemized prices imply all 17 scalar bounds by
\eqref{eq:integer-price}.

\subsection{Total account}

The four quantities entering \eqref{eq:positive-margin} are
\begin{center}
\begin{tabular}{lr}
\toprule
Numerator lower bound&$1.001043559689$\\
Denominator upper bound&$1.000000000042$\\
Four upper-gate charges&$.000390029886$\\
Lower-gate charge including cross-term&$.000057167627$\\
\midrule
Net normalized surplus&$\mathbf{0.000596362134}$\\
\bottomrule
\end{tabular}
\end{center}
Every quantity uses witness 2, the 40-subcell numerator, the common scale
\(\rho_*^{-38}\), and the same physical normalizer \(37h^{37}\). This
completes the numerical part of Theorem \ref{thm:main}.

\section{Formal assembly and theorem interface}\label{sec:formal}

The final formal entry is
\texttt{PrimeGap37.ExtZ.gap168} in module \texttt{Target168ExtZAssembly}
\repo. It is compiled with Lean 4.35.0. Its conclusion is literally
\[
 \liminf_{n\to\infty}
 \left((\texttt{Nat.nth Nat.Prime}(n+1):\texttt{EReal})
 -(\texttt{Nat.nth Nat.Prime}\ n:\texttt{EReal})\right)\leq168,
\]
with the liminf taken at \(\texttt{atTop}\). The tuple and the successor
conversion are the fixed objects of Sections \ref{sec:data} and
\ref{sec:positivity}.

Schematically, its full function type is
\begin{align}
&\DeligneKatz(19)\to
 \forall K\geq0,\ \WeilTwo\to\FKM(K)\to\notag\\
&\quad \forall\rho,\ \Removed(\rho)\to
 (\forall t\,a,\ \CRT(t,a))\to\notag\\
&\quad (\forall^\infty x,\ \syPhysical(x))\to
 (\forall^\infty x,\ \syDivisor(x))\to\notag\\
&\quad \HighIntegrals\to H_1\leq168.
\label{eq:formal-type}
\end{align}
Here \(\forall^\infty x\) means \(\forall^\infty x:\N\ \texttt{in atTop}\)
in Lean. Appendix \ref{app:inputs} expands each predicate. The nonnegativity
condition accompanies \(K\), and the 60 integral inequalities are packaged as
\(\HighIntegrals\).

Two auxiliary public theorems isolate the dependency split.
\path{ExtZ.distribution_root} takes the seven analytic inputs to
\texttt{RoughChoice.Distribution RoughChoice.root}. Similarly,
\path{ExtZ.margin_values_actual} takes \(\HighIntegrals\) to
\[
 \texttt{RoughChoice.unit * RoughChoice.reserve}
 \leq\texttt{RoughChoice.margin}.
\]
The final theorem applies the original conditional comparison to these two
results and to the discharged integer/readout premises.

The eight premises of the earlier interface
\texttt{RoughCost.conditional\_values} are instantiated as follows.
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.64\textwidth}}
\toprule
Original premise&Actual provider and retained arguments\\
\midrule
\texttt{hr}&\path{PreFRO.fInput}, \path{PreX.y_input},
\path{PreFRO.yInput_to_R}, and \path{ExtR.distribution};
the seven analytic inputs remain.\\
\texttt{hs}&\texttt{PreKN.itemPrice}; the 60 high integral inequalities
remain.\\
\texttt{hd}, \texttt{hn}&\texttt{ExtI.hd}, \texttt{ExtI.hn}.\\
\texttt{hi}, \texttt{hj}, \texttt{hk}&\texttt{ExtJ.rawI\_all},
\texttt{ExtJ.rawJ\_all}, \texttt{ExtJ.rawK\_all}.\\
\texttt{hf}&\texttt{PreKN.fail\_le\_tinyMass}.\\
\bottomrule
\end{tabular}
\end{center}
The root conversion preserves the original tests, thresholds, shifted
windows, modulus families, coherent representatives, and unit centres. The
integer contraction uses the same three rows, matrix, Gram matrix, and full
signed contraction on both sides.

The recorded \texttt{\#print axioms} output for each of
\path{ExtZ.distribution_root}, \path{ExtZ.margin_values_actual}, and
\path{ExtZ.gap168} is
\[
 [\texttt{propext},\ \texttt{Classical.choice},\ \texttt{Quot.sound}].
\]
This output lists the kernel axioms of the theorem constants. The explicit
function arguments in \eqref{eq:formal-type} are the formal counterparts of
the published analytic statements and certified integral bounds used in
Theorem \ref{thm:main}.

\begingroup
\emergencystretch=2em
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\appendix
\section{Published analytic statements and integral bounds in the formal interface}\label{app:inputs}

This appendix records the external statements supplied as arguments to
\texttt{ExtZ.gap168} in the same order. Each analytic statement is a precise
specialization of its cited published result, and the integral statement is
certified by the data in Section \ref{sec:certificate} and Appendix
\ref{app:cells}. The written proof invokes these results directly, while the
Lean interface exposes them as arguments to the formal assembly.
The notation for the two Poisson identities is that of Section
\ref{sec:trilinear}; the corresponding formal predicates are named after
each statement. The first five inputs hold universally in the displayed
variables. The last two hold eventually in the natural-number variable
\(x\to\infty\). Throughout this appendix,
\(\litLoss(x)=x^{7.8078125\cdot10^{-9}}\).

\begin{assumption}[Rank-four Deligne--Katz bound; \texttt{ExtR5.DeligneKatzRankFour 19}]
\label{input:dk}
For every prime \(p\geq19\), every nontrivial additive character
\(\psi:\Fp\to\C^\times\), and every \(c\in\Fp^\times\),
\[
 \left|p^{-3/2}\sum_{\substack{u,v,w,t\in\Fp\\uvwt=c}}
 \psi(u+v+w+t)\right|\leq4.
\]
This is the \(m=4\) specialization of \cite[Proposition 6.9 and Remark
6.10]{Polymath8a}. The formal chain proves the remaining small-prime cases
and the lift to \texttt{AllIncidenceRankFourBounds} separately.
\end{assumption}

\begin{assumption}[Uncorrected rank-two Weil bound; \texttt{PreFlat.WeilTwo}]
\label{input:weil}
Let \(U_p(z)\) be the uncorrected normalized rank-two trace at the standard
nontrivial additive character, extended by zero when \(z\) is not a unit.
Thus, with \(e_q(y)=\exp(2\pi i y/q)\) and a star denoting summation
over units, \(U_p(z)=p^{-1/2}\sum_{u\bmod p}^{*} e_p(u+z/u)\)
for \(z\ne0\).
For every prime \(p\) and every \(z\in\Z/p\Z\),
\[
 |U_p(z)|\leq2.
\]
The predicate makes no correction at zero or at other nonunits.
\end{assumption}

\begin{assumption}[Four affine rank-two correlations; \texttt{PreFlat.FKM K}, \(K\geq0\)]
\label{input:fkm}
There is a fixed \(K\geq0\) such that for every prime \(p\) and all
\(a,b,r,s,m,n\in\Fp\) satisfying
\[
 a\ne0,\quad b\ne0,\quad as\ne br,\quad m\ne0,\quad n\ne0,\quad n\ne m,
\]
one has
\begin{align}
\Bigl|\sum_{k\in\Fp}
 &\overline{U_p((r+ak)/m)}U_p((s+bk)/m)\notag\\
 &\qquad\cdot U_p((r+ak)/n)\overline{U_p((s+bk)/n)}\Bigr|
 \leq K\sqrt p.
\label{eq:fkm-input}
\end{align}
The two conjugations are those of \texttt{squareLocal}. This is the
four-distinct-affine-transform specialization of
\cite[Corollaries 3.3--3.4]{FKM15} used by Song--Yue.
\end{assumption}

\begin{assumption}[First Poisson removal; \texttt{Removed}]
\label{input:removed}
Let \(t=(t_1,t_2,t_3)\) range over triples of positive integers. Put
\(P(t)=\prod_i t_i\), \(b(t)=\rad P(t)\), \(A(t)=\prod_i\rad t_i\)
and \(\ell(t,h)=\prod_i(h_i/t_i)\) under the divisibility conditions below.
There is a complex function
\(\rho\) on triples such that
\[
 |\rho(t)|\leq A(t)/b(t)^2
\]
for every \(t\), and the following local identity holds. For every positive
squarefree \(q\), Fourier triple \(h\in(\Z\setminus\{0\})^3\), and triple \(t\)
satisfying \(\fpart(q,|h_i|)=t_i\) for \(i=1,2,3\), and for all integers
\(a\ge0,\ m\ge1\) coprime to \(q\),
\begin{align}
&\operatorname{complete}\!\left(
 \texttt{stdAddChar},\frac{\texttt{unitOfCoprime}(a)}
 {\texttt{unitOfCoprime}(m)},h_1,h_2,h_3\right)\notag\\
&\qquad =q\,\rho(t)\,
 \operatorname{kl}\!\left(t,a,q/b(t),m,\ell(t,h)\right).
\label{eq:removed-input}
\end{align}
Here \(\fpart(q,r)=\prod_{p\mid q}p^{v_p(r)}\), so that
\(\ell(t,h)\ne0\) and \((\ell(t,h),q)=1\). Write \(S_q\) for the
uncentred sum \(S\) of Section \ref{sec:trilinear} and
\(K_q(y)=q^{-1}S_q(y;1,1,1)\). The left side is \(S_q(a/m;h_1,h_2,h_3)\).
For \(d=q/b(t)\) the surviving trace is
\(\operatorname{kl}(t,a,d,m,\ell)=K_d(aP(t)\ell/(b(t)^3m))\).
This uses the unit group modulo 1 with its single element when \(d=1\).
The two fields of
\texttt{Removed} are precisely the size bound and
\eqref{eq:removed-input}; see \cite[Lemma 3.32]{SongYue176}.
\end{assumption}

\begin{assumption}[Second Poisson DFT/CRT identity; \texttt{PreSecond.CRT t a}]
\label{input:crt}
For every triple \(t\) and natural number \(a\), the following holds. Let
\(r,p\in\N^2\), \(v\in\N\), and write
\[
 U=(\operatorname{reduce}r)_1,\quad V=(\operatorname{reduce}r)_2,\quad
 W=v\,\operatorname{common}(r),\quad J=\operatorname{effective}(a,t).
\]
Here \(\operatorname{common}(r)=(r_1,r_2)\), and \(\operatorname{reduce}\)
divides both entries by this gcd. The hypothesis \texttt{InZero}, together
with \((U,V)=1\), requires positive squarefree pairwise coprime \(U,V,W\)
with
\[
 (aP(t)b(t),UVW)=1,\qquad (p_1,UW)=(p_2,VW)=1.
\]
On these moduli write \(J=aP(t)/b(t)^3\), reduced in each unit group.
Set \(C(v,r)=UVW\). The DFT on the left below is the unnormalized sum
\[
 \sum_{\ell\bmod UVW}^{*}
 K_{UW}(J\ell/p_1)\overline{K_{VW}(J\ell/p_2)}\,e_{UVW}(c\ell).
\]
To specify its factors, put
\[
 T_q(A,c)=\sum_{h\bmod q}^{*}K_q(Ah)e_q(ch),\qquad
 C_q(A,B;c)=\sum_{h\bmod q}^{*}K_q(Ah)\overline{K_q(Bh)}e_q(ch).
\]
For primes \(k\mid U\) put \(U_k=U/k\), and similarly for \(W\). Then
\begin{align*}
 \operatorname{rawLeg}(J,U,V,W,m,c,k)
 &=k^{-1/2}T_k\left(\frac{J}{m(WU_k)^3},\frac{c}{VWU_k}\right),\\
 \operatorname{localC}(J,U,V,W,p_1,p_2,c)
 &=\prod_{k\mid W}C_k\left(\frac{J}{p_1(UW_k)^3},
             \frac{J}{p_2(VW_k)^3};\frac{c}{UVW_k}\right).
\end{align*}
At zero, \(\operatorname{kernel0}\) is the product
\[
 T_U\left(\frac{J}{p_1W^3},0\right)
 \overline{T_V\left(\frac{J}{p_2W^3},0\right)}
 C_W\left(\frac{J}{p_1U^3},\frac{J}{p_2V^3};0\right).
\]
Define the raw Fourier value at \(c\in\Z\)
as
\[
 \operatorname{kernel0}(aP(t),b(t),U,V,W,p_1,p_2)
\]
when \(c=0\), and otherwise as
\begin{align}
\sqrt{UV}\,
 &\Bigl(\prod_{k\mid U}\operatorname{rawLeg}(J,U,V,W,p_1,c,k)\Bigr)\notag\\
 &\cdot\overline{\Bigl(\prod_{k\mid V}
 \operatorname{rawLeg}(J,V,U,W,p_2,-c,k)\Bigr)}
 \operatorname{localC}(J,U,V,W,p_1,p_2,c).
\label{eq:raw-fourier}
\end{align}
Then, for every \(c\in\Z\),
\[
 \dft(C(v,r),G(t,a,v,r,p))(c)=\operatorname{rawFourier}(t,a,v,r,p,c).
\]
The products run over prime factors, all inverses are taken in their own
modulus, and the negative frequency on the \(V\)-leg precedes conjugation.
This is the exact CRT factorization of \cite[Equation (12.9)]{Astra182}.
\end{assumption}

\begin{assumption}[Primitive shared sixth trace, eventually; \texttt{PreUX.sy\_physical}]
\label{input:syphysical}
For every sufficiently large natural number \(x\), and for every real
\(1\leq M\leq x\) and every natural \(N\),
\[
 \syPhysical(x,2,2,M,\litLoss(x),N)
\]
holds. We expand this predicate completely. A coherent system \(a\) chooses
a unit at every prime. For \(B(i,k)\) an \(N\)-by-\(N\) complex matrix,
\(\operatorname{sixthTrace}(B)=\operatorname{tr}((BB^*)^3)\), and
\[
 \operatorname{physicalMean}_r(B)=
 \frac1{\vphi(r)^2}\sum_{i,k\in(\Z/r\Z)^\times}
 \operatorname{sixthTrace}(B(i,k)).
\]
For \(m:\operatorname{Fin}N\to\N\),
\(\operatorname{translated}(m,2,M)\) means that \(m\) is injective and that
there is \(\ell\in\Z\) with
\(\ell\leq m_j\leq\ell+2M\) for every \(j\). For each pair \(i,k\) of
physical units, the primitive matrix \(\operatorname{primitive}(a,m,n,S,T)\)
has, in the notation of Input \ref{input:crt}, entries
\[
 B(i,k)_{\alpha\beta}=
 \begin{cases}
 \displaystyle\prod_{p\mid r}C_p\left(
   \frac{a_pk}{i^2m_\alpha},\frac{a_pi}{k^2n_\beta};1\right),
    & \alpha\in S,\ \beta\in T,\\
 0,&\text{otherwise}.
 \end{cases}
\]
All unit arguments are reduced modulo the prime in the product.
The predicate \texttt{SYPrimitive} asserts that
for every squarefree \(r\neq0\) with \(r\leq x^2\), every coherent \(a\),
every pair \(m,n\) satisfying \(\operatorname{translated}(\cdot,2,M)\), and
every pair of finite index sets \(S,T\) such that
\[
 \forall x\in S,\ (m_x,r)=1,\qquad
 \forall y\in T,\ (n_y,r)=1,
\]
one has
\[
 \operatorname{physicalMean}_r(
 \operatorname{primitive}(a,m,n,S,T))
 \leq\litLoss(x)(r^3M^4+r^2M^6).
\]
Thus the finite labels, fixed subsets, coprimality conditions, and
\(\vphi(r)^2\) normalization are part of the input itself. This is the
physical-average statement of \cite[Lemma 8.25]{SongYue176}. The
zero-frequency Schatten compression is a separate step in the proof of
\cite[Lemma 8.30]{SongYue176}, not an additional assertion in A.6.
\end{assumption}

\begin{assumption}[Selected-divisor correlation, eventually; \texttt{PreUX.sy\_divisor}]
\label{input:sydivisor}
For every sufficiently large natural number \(x\), every real
\(1\leq M\leq x\), and every natural \(1\leq d\leq x\),
\[
 \syDivisor([1,\lfloor2M\rfloor],M,d,\litLoss(x))
\]
holds, where the interval consists of positive integers and one selector is
used for each modulus. To expand \texttt{SY828}, let \(I\) be a finite
positive short interval and put \(\operatorname{six}(I)=I^3\times I^3\).
For \(\zeta\in(\Z/q\Z)^\times\) and \(v\in\operatorname{six}(I)\), put
\[
 t_q(\zeta,m)=
 \begin{cases}
 \prod_{p\mid q}\bigl(U_p(\zeta_p/m)-p^{-3/2}\bigr),&(m,q)=1,\\
 0,&(m,q)>1,
 \end{cases}
\]
\[
 k_q(v)=\sum_{\zeta\bmod q}^{*}
 \prod_{j=1}^{3}t_q(\zeta,v_j)
 \overline{\prod_{j=4}^{6}t_q(\zeta,v_j)} .
\]
Here \(\zeta_p\) is the reduction of \(\zeta\) modulo \(p\).
For a finite family \(A\) of positive integers,
define
\[
 \operatorname{selectedMoment}(I,A)=
 \sum_{v\in\operatorname{six}(I)}
 \left|\sum_{q\in A}k_q(v)\right|^2,
\]
\[
 \operatorname{syMoment}(X,M,D)=X^4M^3+
 X^3M^6(D^{-1}+(D/M)^6).
\]
The predicate \texttt{SY828}\((I,M,U,C)\) is the following assertion.
For every positive integer \(F\), every finite family \(A\) of positive
integers, every selector \(D:A\to\N\), and every real \(1\leq L\leq M\), if
for every \(n\in A\)
\[
 n\text{ is squarefree},\qquad U\leq2Fn,\qquad Fn\leq2U,
\]
\[
 D(n)\mid n,\qquad L\leq D(n)<2L,
\]
then
\[
 \operatorname{selectedMoment}(I,A)
 \leq C\,\operatorname{syMoment}(U/F,M,L).
\]
Thus the modulus family is dyadic in both directions, and each selected
divisor satisfies the explicit dyadic interval condition. The top-level call
uses \(I=[1,\lfloor2M\rfloor]\), \(U=d\), and \(C=\litLoss(x)\).
This is \cite[Lemma 8.28]{SongYue176} on the complete positive short
interval.
\end{assumption}

\begin{assumption}[The 60 fixed integral inequalities; \texttt{PreKN.HighIntegrals}]
\label{input:highintegrals}
For every \(p=(k,j)\) in
\begin{align}
\Bigl(\{6,\ldots,17\}\times\{1,\ldots,7\}\Bigr)
 \setminus\Bigl\{(k,j):{}&(j=5,\ k<11)\ \text{or}\\
 &(j=6,\ k<15)\ \text{or}\ (j=7,\ k<16)\Bigr\},
\end{align}
the original diagonal rough-spectrum integral satisfies
\[
 \texttt{value}(j+1)(\texttt{inner}\ k\ k)
 \leq\texttt{rate}(k,j)/10^{14}.
\]
There are 60 such pairs. The exact rates are listed in Table
\ref{tab:highcells}. The 110 remaining items of the 17-by-10 price statement
are proved in the kernel.
\end{assumption}

\section{The 60 retained integral cells}\label{app:cells}

In Table \ref{tab:highcells}, \(N=j+2\) is the number of prime factors and
the rate is the integer \(C_{k,j}\) in \eqref{eq:item-price}. The six rows
with rate zero are part of the same \(\HighIntegrals\) interface input.

\begin{longtable}{rrrr|rrrr}
\caption{Retained cells and upper rates in units of \(10^{-14}\).}
\label{tab:highcells}\\
\toprule
$k$&$j$&$N$&rate&$k$&$j$&$N$&rate\\
\midrule
\endfirsthead
\toprule
$k$&$j$&$N$&rate&$k$&$j$&$N$&rate\\
\midrule
\endhead
6&1&3&5242904297000&11&4&6&22\\
6&2&4&231834774282&11&5&7&1\\
6&3&5&529094075617&12&1&3&7832149965860\\
6&4&6&0&12&2&4&1154398588860\\
7&1&3&5596059516938&12&3&5&850830762201\\
7&2&4&274193647958&12&4&6&686815151\\
7&3&5&626827920479&12&5&7&578124\\
7&4&6&0&13&1&3&8401666952598\\
8&1&3&6037070331245&13&2&4&1353796392043\\
8&2&4&330883776187&13&3&5&893730859146\\
8&3&5&724230419775&13&4&6&11952709479\\
8&4&6&0&13&5&7&20181806\\
9&1&3&6393338192789&14&1&3&9391141463262\\
9&2&4&383405127989&14&2&4&939515981190\\
9&3&5&812793877240&14&3&5&1159876893685\\
9&4&6&0&14&4&6&98641819233\\
10&1&3&6944926066834&14&5&7&395701476\\
10&2&4&496067956217&15&1&3&10336439134942\\
10&3&5&942011941454&15&2&4&475146819913\\
10&4&6&0&15&3&5&258057366291\\
11&1&3&7380615188012&15&4&6&172433648400\\
11&2&4&785757418865&15&5&7&415205631\\
11&3&5&919814553771&15&6&8&0\\
16&1&3&10433577514655&17&1&3&10378364229228\\
16&2&4&608103028782&17&2&4&1193871614382\\
16&3&5&522169471252&17&3&5&937501156463\\
16&4&6&361104131729&17&4&6&479978088658\\
16&5&7&2781443&17&5&7&8078753010\\
16&6&8&1&17&6&8&125650\\
16&7&9&1&17&7&9&12689\\
\bottomrule
\end{longtable}

\section{Lean correspondence and reproduction}\label{app:reproduction}

The project source, fixed witness, numerical certificates, formal modules,
and replay instructions are collected at the project repository \repo.
That is the sole source location used for the present development.

The formal toolchain is Lean 4.35.0, commit
\texttt{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}. The assembly receipt
records successful compilation of the probe, assembly, and independent audit
in a fresh output directory. In the release checkout, the commands from
the repository root are
\begin{verbatim}
python -B scripts/verify_numerics.py --full
python -B scripts/reproduce.py
\end{verbatim}
The first replays the numerical evidence and the second builds the
release targets. In the separate assembly supplement, the command used
for the assembly receipt is
\begin{verbatim}
pwsh -NoProfile -File replay.ps1 -BuildDir build/replay-new -Fresh
\end{verbatim}
The supplement first checks the 63 frozen direct-entry fingerprints and then
runs serially. The expected audit prints the full types of
\texttt{ExtZ.distribution\_root},
\texttt{ExtZ.margin\_values\_actual}, and \texttt{ExtZ.gap168}, followed by
the three kernel-axiom lists stated in Section \ref{sec:formal}.

The assembly source digest is
\begin{center}
\texttt{51ea1e49c7425508f00638f17054332021750fdcaad59b9e7a3df4401134d88d}.
\end{center}
The fixed witness digest is given in Section \ref{sec:certificate}.
The numerical certificate retains the original exact rational data: the 60
cells of Appendix \ref{app:cells}, the three lower-gate caps, the twelve
upper-gate readouts, and the final integer comparison. Reproduction of the
paper requires only a standard \LaTeX\ installation with
\texttt{pdflatex} and \texttt{bibtex}; no numerical program is run during
paper compilation.

For the mathematical dependency check, the main correspondences are:
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.58\textwidth}}
\toprule
Written statement&Formal object\\
\midrule
Coherent distribution, Section \ref{sec:recovery}&
\texttt{ExtZ.distribution\_root} and
\texttt{RoughChoice.Distribution RoughChoice.root}\\
Positive normalized margin, Sections
\ref{sec:positivity}--\ref{sec:certificate}&
\texttt{ExtZ.margin\_values\_actual}\\
60 high cells, Appendix \ref{app:cells}&
\texttt{PreKN.HighIntegrals} and \texttt{PreKN.highCells\_card}\\
Two integer comparisons&\texttt{ExtI.hd}, \texttt{ExtI.hn}\\
Twelve upper-gate readouts&\texttt{ExtJ.rawI\_all},
\texttt{ExtJ.rawJ\_all}, \texttt{ExtJ.rawK\_all}\\
Failed lower-gate mass&\texttt{PreKN.fail\_le\_tinyMass}\\
Prime-gap conclusion&\texttt{ExtZ.gap168}\\
\bottomrule
\end{tabular}
\end{center}
The paper's external analytic references and their precise theorem locations
are the ones displayed in Sections \ref{sec:moduli}--\ref{sec:trilinear} and
Appendix \ref{app:inputs}.

\section*{Contributions and AI disclosure}

Kimi K3.1 Pro designed the mathematical route, carried out the main
derivations, closed the proof, and performed the final assembly
formalization. OpenAI GPT 6.2 Astra contributed independent auditing,
verification, corrections, and several inputs. MiniMax M4 contributed part
of the formal translation. Xinrui Li supplied the prompts, assigned tasks,
and organized the work.

The paper uses AI-generated mathematical and formal material under the
author's direction. The named contributions describe the division of work;
the author is responsible for the presentation and for the decision to
release the source and certificates.

\end{document}